\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hmargin=27mm,top=28mm,bottom=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array,booktabs,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Strongly aperiodic spectral three-balls},
 pdfauthor={Shiwei Chen},pdfsubject={Translational tiling, spectral sets and the domino problem}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}
\newcommand{\per}{\operatorname{Per}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}

\title[Strongly aperiodic spectral three-balls]{Strongly aperiodic spectral three-balls}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 24, 2026}
\subjclass[2020]{Primary 52C22, 42B05. Secondary 03D35, 42C15, 57Q15}
\keywords{Translational tiling, spectral set, piecewise linear ball, Wang tiles,
domino problem, exponential Riesz basis}

\begin{document}
\begin{abstract}
We construct a spectral rational PL three-ball that tiles by
translations, yet no such tiling has a nonzero period. More generally,
from a Wang system we compute a PL three-ball and a finite subset of
the three-dimensional integer lattice. Both have explicit spectra
on every input. Each tiles exactly when the system tiles the plane,
and every tiling has trivial translation group. Thus some spectral
PL three-balls do not tile, and tileability under these promises is
co-RE-complete. We synchronize two cyclic tiling systems and realize
their equations by cutting and lifting a partition of the three-torus.
We give a separate rational mesh, geometric obstructions and a Riesz
basis bound for a different, periodically tiling three-ball.
\end{abstract}
\maketitle

\section*{Introduction}
Our first ball has a spectrum invariant under every integer translation.
Every nonzero translation changes the centers of any tiling
by that ball. We can even prescribe the frequencies before deciding
whether a tiling exists.

We write $A\oplus T=G$ if addition is a bijection from $A\times T$ onto
the discrete abelian group $G$. We call $A$ a \emph{complement} of $T$.
For a bounded measurable set $U\subset\R^d$ of positive measure,
a translational tiling has centers $A$ satisfying
\[
                 \sum_{a\in A}\ind_U(x-a)=1
                   \qquad\text{for almost every }x\in\R^d .
\]
Only translations are allowed. In either setting
$\per(A)=\{v:A+v=A\}$. A set is \emph{strongly aperiodic under
translations} if it tiles and every complement has trivial period
group. Full periodicity means invariance under a full-rank lattice,
or a subgroup of finite index in the discrete setting.

Write $e(t)=\exp(2\pi\mathrm i t)$. A spectrum consists of frequencies
whose exponentials $e(\lambda\cdot x)$ form an orthogonal basis, with
Lebesgue measure in space and counting measure for finite sets.
Normalization divides by the square root of the volume or cardinality.
A PL ball is a polyhedron piecewise linearly homeomorphic to a simplex.
A Wang system specifies a finite alphabet and two ordered adjacency
relations on the square grid, with no seed.

\begin{theorem}\label{thm:main}
There is an algorithm which takes a Wang system $W$ to
a finite nonempty set $F\subset\Z^3$ and a compact rational polyhedral
PL three-ball $\Omega\subset\R^3$ with the following properties.
\begin{enumerate}
\item On every input it supplies a rational spectrum for $F$
modulo $\Z^3$ and a spectrum $\Lambda+\Z^3$ for $\Omega$, with
$\Lambda\subset\mathbb Q^3$ finite.
\item The following are equivalent. The system $W$ tiles $\Z^2$,
$F$ tiles $\Z^3$, and $\Omega$ tiles $\R^3$ by arbitrary real
translations.
\item For either output, every tiling has $\per(A)=\{0\}$.
\end{enumerate}
The same statements hold for the open interior of $\Omega$.
\end{theorem}

\begin{corollary}\label{cor:examples}
There exists a strongly aperiodic spectral rational PL three-ball.
There also exists a spectral rational PL three-ball with no translational
tiling.
\end{corollary}
\begin{proof}
Allow both self-adjacencies of a single symbol for the first example.
For the second, forbid one of them. Theorem~\ref{thm:main} computes
the spectrum in both cases.
\end{proof}

\begin{corollary}\label{cor:decision}
For either class in Theorem~\ref{thm:main}, deciding tileability
is co-RE-complete under computable many-one reductions, even with
the indicated spectrum supplied and the promise that all tilings
have trivial period group. Three is the least dimension for strong
translational aperiodicity and for undecidability in these classes.
\end{corollary}

Rational polyhedra are specified by finite rational triangulations.
The decision problem has existence as its positive answer.
The term co-RE means that negative answers are recursively enumerable.
A negative input meets the universal period promise vacuously. Section~\ref{sec:decision}
also proves the upper bound without testing the promises. The dimension
claim concerns finite lattice sets and rational polyhedral balls.
The least dimension for spectral separation alone is a separate question.

\subsection*{How the construction works}
We begin with two finite lists of tiling equations on groups
$\Z^2\times C_{m_i}$. Each list has a common spectrum and admits
a common complement exactly on positive inputs. Any such complement
has trivial stabilizer. In $\Z^3$ we require one set $A$ to have
two prescribed sums $B_i=A\oplus H_j$ with $j\ne i$. Each sum
can have periods only parallel to a specified coordinate axis.
These axes are transverse. The difficulty is to construct the same
binary indicator $1_A$ for both projections. Alternating the active
system with parity solves this problem. A compensating shear makes
the two sets of characters compatible as well.

Section~\ref{sec:single} combines the lattice equations into a single
tile. For the ball we go back to the simultaneous equations.
Each equation prescribes the integer fiber above an open piece of
the torus. We cut all seams before taking lifts, arrange the closed
contacts in a tree, and use three pairs of small facets to register
arbitrary real tilings. The spectra depend only on the fibers.

\subsection*{Related work}
Table~\ref{tab:precedents} compares the precise motion groups and
conclusions; in particular, existence for congruent copies need not
imply existence with translations alone.

\begin{table}[tp]
\caption{Earlier results and the scope of Theorem~\ref{thm:main}.}
\label{tab:precedents}
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}P{.192\linewidth}P{.37\linewidth}P{.39\linewidth}@{}}
\toprule
Source & Earlier statement & Distinction here\\
\midrule
Greenfeld and Tao \cite{GT1,GT2}
& Failure of full periodicity in high dimension. Decorated Sudoku
and undecidable monotiling of periodic subsets of virtually planar groups.
& We use the two-prime rules twice, synchronize the two lifts in
dimension three and exclude individual periods.\\
\addlinespace
Greenfeld and Kolountzakis \cite{GK}
& Connected counterexamples, including connected spectral nontiles
in dimensions at least five.
& The negative outputs are rational PL balls in dimension three
with a periodic spectrum.\\
\addlinespace
OpenAI \cite{OAI}, 23 Sept.\ 2026
& A finite tile in $\Z^3$ and its cube thickening exclude fully
periodic tilings. The construction in Proposition~7.2 retains a period.
& We adapt the cyclic tests. The two transverse projections eliminate
every nonzero translation period.\\
\addlinespace
Demaine and Langerman \cite{DL}
& Co-RE-completeness for translation tiling by one face-connected
polycube in dimension three.
& The output has a PL-ball topology and a supplied spectrum
regardless of the Wang answer.\\
\addlinespace
Tsiokos \cite{Chair}, Chair44
& A rational polyhedral three-ball tiles by congruent copies,
reflections allowed. Every such tiling lacks translation periods.
& We obtain existence by translations alone on positive inputs.
We make no assertion about allowing rotations or reflections.\\
\addlinespace
Pope \cite{Pope}, Theorems A and B
& With reflections allowed, the polycubes in A force trivial
symmetry and have nonmanifold edges. The 56-cube ball in B has
maximum tiling symmetry group order eight.
& The two statements concern different objects. We require trivial
translation group for every translational tiling, with spectrality
and the Wang equivalence.\\
\addlinespace
Chen \cite{Chen}, Theorems 1 and 2
& The earlier ball transfer adds three dimensions and forces a
unit height period. Its spectral aperiodic ball construction
goes from $d$ to $d+7$.
& We realize the equations directly on the three-torus, avoiding
the stacking period.\\
\bottomrule
\end{tabular}
\end{table}

The construction draws on the dependence, cycle and activation
tests in \cite[\S\S3--4]{OAI} and the difference-set argument
in \cite[Lemma~6.1]{OAI}. We give the modified tests in full.
The decorated-board theorem is the main external number-theoretic
input. For the reduction strength we use the full-plane construction
of Durand, Romashchenko and Shen \cite{DRS}. The proof does not
require a formal compiler for Wang systems.

\subsection*{Separate results}
Section~\ref{sec:mesh} gives an exact example of the geometry
with $295\,976$ tetrahedra. Its finite quotient is a periodic
control. Section~\ref{sec:shape} treats star centers, smooth
boundaries and weak tiling. Section~\ref{sec:riesz} gives a finite
criterion for nonspectrality and proves $B/A>1301/1299$ for every
exponential Riesz basis of a separate periodically tiling PL
three-ball, using squared synthesis bounds.

\section{Two parities in a cyclic tiling system}\label{sec:cyclic}

Write $C_b=\Z/b\Z$ and let $[v]_b$ denote the least nonnegative
residue. Intervals indexing finite sets are integer intervals. A family
of equations has a \emph{common complement} if the same $A$ solves
$A\oplus T=G$ for all its tiles $T$. A common spectrum gives a square
character matrix with orthogonal columns on each tile. All the lists
below are finite and computable before deciding solvability.

We use $(p,q)=(53,59)$ and $(61,67)$ in two systems with disjoint
sets of odd prime factors. Each prime exceeds $48$, as required
in \cite[(4.3)]{GT2}. In one system put
\[
 u=pq,\qquad s=u^2,\qquad D=2s^2.
\]
Choose $\epsilon\in\{0,1\}$, with opposite choices in the two
systems. We call $x\equiv\epsilon\bmod 2$ the active parity. This
usage is independent of the activity of a particular digit defined
below. We will prove the following statement in this section
and Section~\ref{sec:chars}.

\begin{proposition}\label{prop:cyclic}
One can compute an integer $m=2M$ with $M$ odd and a family of
equal-size finite tiles in $\Z^2\times C_m$ with these properties.

\begin{enumerate}
\item If a common complement exists, $W$ tiles the plane. Every common complement
has trivial period group.
\item If $W$ tiles, there is a common complement whose restriction to
$x\not\equiv\epsilon\bmod 2$ is independent of $y$ and depends on $x$
only modulo $m$. Any fixed shift of the active row origin is possible
with this same inactive restriction.
\item All tiles have a common computable spectrum with phases
$\theta x+\nu v/m$, $v\in C_m$, satisfying
$M\theta+\nu/2\equiv0\bmod 1$.
\end{enumerate}

\end{proposition}

\subsection{Words and auxiliary channels}

Replace an empty alphabet by a single symbol forbidden to neighbor
itself. On the board $\{0,\ldots,s-1\}\times\Z$, use
$\Sigma=\mathbf F_p^\times\times\mathbf F_q^\times\times W$
and the list $\mathcal L$ of \cite[Definition~5.1]{GT2}. The word
read at $(i,y+in)_{i=0}^{s-1}$ must belong to $\mathcal L$ for
every $y,n\in\Z$. By \cite[Proposition~5.2]{GT2}, a board satisfying
this rule with both prime coordinates nonconstant \emph{in each
column} exists exactly when $W$ tiles the quadrant. A plane tiling
restricts to the quadrant. Conversely, translate larger and larger
squares in the quadrant to the origin and take a diagonal limit.
Changing the starting column only changes intercepts.

More explicitly, for an integer form $a i+b$ require that neither prime divide both
coefficients. For $l=p,q$ put $t_l=1$ if $l\nmid a$ and $0$ otherwise. At positions
with $v_l(ai+b)\le t_l$ prescribe prime coordinate $l$ to be the last nonzero
base-$l$ digit of the value, with $v_l(0)=\infty$. Require some locally legal Wang
decoration of $[0,t_p]\times[0,t_q]$ whose value at the valuation pair gives the
word's decoration whenever both inequalities hold. This defines $\mathcal L$ by
finite search on $a,b\bmod p^2q^2$ and the at most four decoration sites. For
$t_l=0$ nondegeneracy forces valuation zero everywhere. Thus the prime projections
satisfy \cite[Definition~4.5]{GT2}. We use the implication from such a nonconstant
board to a legal quadrant tiling in \cite[Proposition~5.2]{GT2} and the digit
rigidity of \cite[Theorem~4.6(ii)]{GT2}.

For the forward construction take any quadrant tiling and decorate the pairs of
valuations of the row at nonzero rows, choosing a fixed decoration at row zero. On
a line of slope $n$ and intercept $y$ with $(n,y)\ne(0,0)$, divide the form
separately for each prime by the common prime power of its coefficients and combine
the resulting coefficients modulo the two prime squares by the Chinese remainder
theorem (CRT). The divided-out valuations shift the small rectangle into the
quadrant. At $(0,0)$ use the constant unit form. For any $w_*\in W$ the three
constant words $(t,t,w_*)$, $t=1,2,3$, are allowed, by slope zero. In this
canonical solution the prime components are the last nonzero digits of the row,
with value 1 at zero. In particular $n\equiv0,\ y\equiv t\bmod u$ gives the pair
$(t,t)$ across the word.

\smallskip
\noindent\emph{Channels.} Take one ordinary channel per column with digit labels
$J_i=\Sigma$ and three seed channels $\eta_t$ with a single digit each. Choose
$P_i=C_{a_i}\times C_{b_i}$ with all $a_i,b_i$ different odd primes, excluding both
Sudoku pairs. Use seed $a_i$'s $(3,5,7)$ and $(11,13,17)$ respectively and seed
$b_i>Ds$. For every digit choose a fresh odd prime
\[
 r_{ij}=A_{ij}a_i+B_{ij}b_i,\qquad A_{ij},B_{ij}\ge 0.
\]
Indeed any integer $r\ge(a_i-1)b_i$ has such a representation.
Take $B\in[0,a_i-1]$ with $Bb_i\equiv r\bmod a_i$, then
$A=(r-Bb_i)/a_i\ge0$. All new primes in the two systems are chosen globally
distinct. Write $r_i=\prod_j r_{ij}$, $K_i=C_{r_i}$ in residue coordinates and
$U_{ij}$ for the subgroup supported on digit $j$. In the pairing $Lk/r_i$, changing
only digit $j$ annihilates all other digit subgroups.

Use the group and subgroup
\begin{align*}
 G&=\Z^2\times C_D\times\prod_i(C_{r_i^2}\times P_i),\\
 H&=\ker\big[(x,y,z,(v_i,c_i)_i)\mapsto(x,y,(k_i=v_i\bmod r_i)_i)\big].
\end{align*}
We use the CRT with the residue in each
factor, so character pairings on digits include the corresponding
modular inverses. Call $k_i$ the low coordinate and $c_i$ the
$P_i$-coordinate. We also call $c_i$ the useful value, since it
carries the dependence constraints. The finite factor is cyclic of order
$m=D\prod_i r_i^2 a_i b_i$. Set $R=\prod_i r_i$ and $h=m/R$. In $C_m$ the subgroup
$H$ has order $h$, with representatives $R[0,h-1]$. Include the tile $H$. Its
complements are graphs over $(x,y,k)$ with values $z,c_i,\beta_i$, writing
\[
 v_i=x+[k_i-x]_{r_i}+r_i\beta_i\bmod r_i^2 .
\]
Here $k$ denotes the tuple of lows. The representation is unique because $v_i$ and
$x+[k_i-x]_{r_i}$ have the same low residue. Thus there is exactly
one graph output at each base $(x,y,k)$. We call $(x,y)$ alone the
free base.

\subsection{Three families of tests}

\smallskip
\noindent\emph{Dependence.} Replace the slice $c_i=0$ of $H$ by its translate by
$g$ having $c_i(g)=0$ and low $i$ zero. The unswitched part at a target base misses
exactly the useful value $c_i$ there, with all other high and useful coordinates
free. The switched part fills the useful value at the shifted base instead. Thus
this is exactly a test of invariance of $c_i$. Use generators of the other low
groups and the free shifts
\[
 (2,-i)\quad\text{for ordinary }i,\qquad (D,0),(0,s)\quad\text{for seeds}.
\]
Consequently ordinary $c_i$ depends only on $k_i$, parity $j=[x]_2$ and
$y+i(x-j)/2$. Seed $c_i$ depends only on $k_i$ and $(x\bmod D,y\bmod s)$. A digit
is active at a free base if there exist two low arguments agreeing outside it which
give different useful values. No simultaneous witnessing low argument is required
for different digits of one channel. For the dependence generators take all
unspecified coordinates of $g$ zero.

\smallskip
\noindent\emph{Cycles.} For distinct channels in a directed cycle with one
specified digit at each, include a tile for every tuple of maps
$d_i:P_{\operatorname{prev}(i)}\to U_{i j_i}$. Take free shift zero, arbitrary $z$,
arbitrary useful offsets $e_i\in P_i$ and all high lifts of the lows $d_i(e_{\rm
prev(i)})$, with zero lows off cycle. At a target base the high lifts and $z$ fill
their coordinates
freely. The tiling condition requires the map below to permute the
tuple of useful offsets. Off the cycle take $d_i=0$.
\[
 e_i\longmapsto e_i+c_i(x,y,k_i-d_i(e_{\operatorname{prev}(i)})).
\]
If one specified digit is inactive, its output is a fixed
translate of $e_i$ independent of the predecessor. Recover it
first and then invert successively around the cycle. If every specified digit is
active, choose two arguments differing only in that digit with different useful
values for each channel. Use the first arguments as target lows. Map zero to zero,
and the preceding difference of useful values (first minus second) to the current
difference of arguments. The zero offsets and the useful differences now collide.
Thus these tests forbid exactly simultaneous activity. Use one cycle through all
ordinary channels in column order for each forbidden word, specifying its symbol at
each channel. In addition use a cycle $(\eta_t,i)$ for each ordinary column $i$ and
each symbol there whose prime pair is not $(t,t)$.

\smallskip
\noindent\emph{Activation.} On $P_i$ take an indexed list $(e_\delta)$ with
multiplicity function
(the first term is the constant one)
\[
 \mu=1+(\delta_0-\delta_1)\otimes(\delta_0-\delta_1).
\]
Choose shifts $\rho_a,\rho_b$ on the indexed list so that both
\begin{equation}\label{eq:1}
 (e_\delta^a+\rho_a(\delta),e_\delta^b),\qquad
 (e_\delta^a,e_\delta^b+\rho_b(\delta))
\end{equation}
list $P_i$ bijectively. This follows by ordering each fiber of the unchanged
coordinate, since both marginals are uniform.

For each ordinary channel form one tile with a batch for each $l\in K_i,\delta$ and
for each seed one tile with batches indexed also by $0\le\tau<D$. Choose distinct
free shifts $(f,g)$ within each tile with
\[
 f=l\bmod r_i,\quad f=\rho_a(\delta)\bmod a_i,\quad f=\rho_b(\delta)\bmod b_i,\quad
 f=0\bmod a_j b_j\quad(j\ne i).
\]
For ordinary channels take $f$ even and $g=-if/2$. For seeds take
\begin{equation}\label{eq:2}
 f=\tau\bmod D,\qquad g=\lfloor\tau/(2s)\rfloor\bmod s.
\end{equation}
The congruences for $f$ use pairwise coprime moduli, with the single even modulus
$2$ or $D$. Taking further multiples of their product ensures distinct shifts even
at repeated list entries. Put $v_i=f\bmod r_i^2$, $c_i=e_\delta$, and use arbitrary
useful offsets and all high lifts of low zero at the other channels. Take arbitrary
$z$ for ordinary tiles and $z=0$ for seed tiles. All tiles have size $h$. In
activation, the $r_i a_i b_i$ choices replace the missing high and useful factors
of the tested channel, with $D$ choices replacing the free $z$ in a seed.
Dependence keeps the moved slice disjoint by its zero useful coordinate, and cycles
retain the arbitrary useful list with independent high lifts.

The incoming graph point is at $(x-f,y-g,k-l\mathbf e_i)$, where only low $i$
changes. The formula for $v_i$ preserves the bracket on addition of $f$, since
$[k_i-l-(x-f)]_{r_i}=[k_i-x]_{r_i}$. Thus the incoming $(c_i+e_\delta,\beta_i)$
must list $P_i\times K_i$ bijectively, with $z$ appended and the extra factor $C_D$
for a seed.

\subsection{From a common complement to a Wang tiling}\label{sec:sound}

At any free base, complete inactivity of an ordinary channel would give useful
counts $r_i\mu$ up to translation, impossible. If seed $i$ were inactive at every
base, its useful value would depend just on $(x\bmod D,y\bmod s)$. Let $Q$ be its
histogram on those $Ds$ bases. Sum the required useful counts over all these target
bases at fixed target lows. Each batch translates the full set of bases
bijectively, even though \eqref{eq:2} samples only $D$ shifts. Dividing by $r_iD$
gives
\[
 Q*\mu=Ds
\]
as a constant function. Indeed each useful target value has $r_i D$ preimages at a fixed
base. Summing the incoming useful counts gives $r_iD(Q*\mu)$, while
the required sum is $r_iD\cdot Ds$. Subtracting the convolution with
the constant one shows that the mixed second difference of $Q$ vanishes, so
$Q(\alpha,\xi)=f(\alpha)+g(\xi)$ with nonnegative integer functions. Indeed take a
row minimizing the first column as $g$ and use the row differences from it as $f$.
Thus $Ds=b_i\sum f+a_i\sum g$, impossible since $b_i>Ds$ and $a_i\nmid Ds$. Each
seed must be active somewhere.

Fix a total order of the symbols. For parity $j$ and board position $(i,m)$ read
the first active symbol on channel $i$ at $(x,y)=(j,m)$. For all $n,y\in\mathbb Z$
the activity sets at $(j+2n,y)$ equal those at $(j,y+in)$ in channel $i$ by
dependence. Thus the simultaneous selected symbols at this free base read precisely
the line of slope $n$ and intercept $y$ in the parity-$j$ board. A forbidden line
would activate every specified digit of its own cycle, which has been excluded.
Each seed forces the prime pair $(t,t)$ across a whole line at one base. Two of the
three distinct seeds must do so \emph{in the same parity}. Both prime components
are therefore nonconstant in every column of at least one board. This gives a Wang
solution.

No such common graph can have a nonzero pure $y$ period. It would descend to that
board, contrary to \cite[Theorem~4.6(ii)]{GT2}. At a fixed column the first digit
is the last nonzero digit of $A+By$ in $\mathbb Z_p$, $B$ a unit, away from a
possible zero. For a period $k>0$, let $d=v_p(k)$ and choose $y$ so $A+By=p^d
c\bmod p^{d+1}$ with $c,c+Bk/p^d$ nonzero modulo $p$. These two digits differ.

In fact \emph{any} period with nonzero free projection would give a fully periodic
common complement. Quotient by that period, obtaining a rank-one finitely generated
abelian group. Each tile projects injectively by uniqueness against its invariant
complement. Write the quotient as $\mathbb Z\times H_f$ with finite $H_f$. Columns
of the center indicator belong to a finite alphabet, and the finitely many
exact-cover equations are finite-range constraints. Use as vertices the allowed
windows of a fixed length exceeding
the constraint range, and as edges the allowed one-column shifts
with matching overlaps. A bi-infinite path repeats a vertex.
Repeating the intervening finite cycle yields a periodic solution. This may change
the complement. Pullback gives a finite-index period subgroup, in particular a pure
$y$ period, already excluded.

A nonzero pure torsion period is also impossible. Every prime divisor
of $m$ divides $h=m/R$, since each factor removed in $R$ occurs
squared in $m$. If the period subgroup inside $C_m$ were nontrivial,
it would contain a subgroup of some prime order $\ell$. There is
only one subgroup of order $\ell$ in $C_m$, and it lies in $H$
because $\ell\mid h$. A nonzero period from $H$ would give two points
of the complement in the same $H$-coset, contrary to the transversal
property forced by the tile $H$.

\subsection{Constructing a complement with a prescribed inactive state}\label{sec:inactive}

For every digit $j$ partition its $r_{ij}$ values into blocks of sizes $a_i,b_i$ as
above, each labelled bijectively by $C_c$ for its size $c$. Keep all other digits
fixed when moving within a block. Let $C_{ij}(k_i)$ be $(w,0)$ or $(0,w)$ for block
label $w$ and size $a_i$ or $b_i$, respectively. Let $T_{ij}(v)$ add $v$ to the
label within that block.

At active parity $\epsilon$ use the canonical Sudoku with $n=(x-\epsilon)/2$ and
row origin $y$ (or $y$ plus any fixed integer). At the other parity use the
constant allowed word $(1,1,w_*)$. Ordinary channels take the symbol digit $j$ on
their line and use
\[
 c_i=C_{ij}(k_i),\qquad \beta_i=T_{ij}(x)k_i .
\]
Only that digit is active. The digit is fixed across ordinary activation batches
because $g=-if/2$ preserves the queried row $y+i(x-[x]_2)/2$ and $f$ preserves
parity. The prescribed output $\beta_i$ specifies the block and final label $w'$.
In an $a_i$ block the target useful pair $(\alpha,\xi)$ requires
\[
 e_\delta^b=\xi,\qquad e_\delta^a+\rho_a(\delta)=\alpha+x-w'.
\]
Thus \eqref{eq:1} determines $\delta$, then the old label, source low and $l$. The
other block uses the second list in \eqref{eq:1}.

We next specify a set of $D$ seed states. For active parity take the $s^2$ states
$((x-\epsilon)/2\bmod s,y\bmod s)$ with the same row origin. For inactive parity
take the $s^2$ possible $x\bmod D$ of that parity, independent of $y$. For fixed
target and fixed $l,\delta$, the $D$ shifts \eqref{eq:2} send the incoming points
through all these states bijectively. On active sources the residue of $\tau$
modulo $2s$ of the required parity gives the first component, and its quotient by
$2s$ gives the second. On inactive sources $\tau$ itself gives the entire state.

Let $P=\prod_{i\ {\rm seed}} a_i$. For seed $i=\eta_t$ take $d_t$ the unique
positive integer below $P$ divisible by $P/a_i$ and congruent to $s^2$ modulo
$a_i$. Put $d_0=s^2-\sum_{t=1}^3d_t$, a positive multiple of $P$. Choose a disjoint
active region of $2d_t$ states for each seed, \emph{all in active parity}, with
$n\equiv0,\ y\equiv t\pmod u$. Each congruence pair has $u^2$ choices, more than
$2P$ for
our primes. Here $P=105$ or $2431$. The divisibility of $d_0$
follows by reduction modulo each seed prime $a_i$. They are pairwise disjoint, and
$s^2>6P$ leaves room on the active parity alone. Leave the other $2d_0$ states in
region zero. On region $t$ only its named seed is active, and in region zero none
is.

Every region consists of copies of the product of $C_{a_i}$ over its inactive
seeds, since the required divisibilities hold. Choose any such labelling, even
mixing parities in a copy. Let $R_v$ add $v$ to each inactive label in its copy,
and let $\lambda$ be any bijection from the states to $C_D$. For state $\sigma$ put
\[
 z=\lambda(R_x\sigma).
\]
Use the ordinary block rule on active seeds. On an inactive seed set $c_i=(w_i,0)$
using its state label and $\beta_i=k_i$. The canonical Sudoku property guarantees
all cycle exclusions. Indeed $n=0\bmod u$ and the shifted row $y=t\bmod u$ make
every sampled row congruent to $t$ at both primes. The seed values obey dependence
because the state factors through $x\bmod D,y\bmod s$ with the chosen origin and
its variation uses only the named low.

At a seed activation target the output $z$ specifies region, copy and shifted
labels of the source. By the offset congruences, subtracting $x$ recovers every
other inactive label. If the tested seed is active, this identifies the whole
source state. Its coordinates and the target recover $\tau$ independently of
$l,\delta$ by \eqref{eq:2}, and ordinary inversion recovers $\delta,l$. If
inactive, the incoming low is known from $\beta_i$, and its label satisfies
\[
 \alpha=w_i+e_\delta^a,\qquad \xi=e_\delta^b,\qquad
 w'_i=w_i+x-\rho_a(\delta).
\]
Eliminating $w_i$ gives $e_\delta^a+\rho_a(\delta)=\alpha+x-w'_i$.
List \eqref{eq:1} determines $\delta$, then $w_i$, the state, and $\tau$. This
proves exact covering. On inactive parity the entire output above a fixed low tuple
is independent of $y$ and periodic modulo $m$ in $x$, since every block length,
$D$, and every $r_i^2$ divides $m$. It is also independent of the chosen active row
origin.

\section{A common spectrum with controlled parity}\label{sec:chars}

Only the three constant allowed words will enter the dual construction.
In particular we may construct the characters even when there is no Wang tiling.
Index the characters by
\[
 z^*\in C_D,\qquad s_i\in C_{r_i},\qquad P_i^*=(\alpha_i,\xi_i)\in C_{a_i}\times C_{b_i}.
\]
For each parity of $z^*$ partition its $s^2$ possible values into
four regions of sizes $d_0,d_1,d_2,d_3$. Within each region use copies
of the product of its inactive label groups, as in Section~\ref{sec:inactive}.
These sizes have exactly the required divisibilities. No geometric
location constraint is imposed on this dual partition. Use a parity-preserving
bijection to $C_D$ \emph{after} subtracting $\alpha_i$ from every inactive label to
define $U$. Thus $U=z^*\bmod 2$ for all useful frequencies.

At region $t>0$ select the allowed constant word $(t,t,w_*)$, and at region zero
select $t=1$. At ordinary channels use the corresponding digit, at active seeds the
unique digit. On these channels look at the block of the dual digit of $s_i$ with
label $w$ and size $c$. Set $\gamma_i=w/c$ and form $L_i$ from $s_i$ by subtracting
$\alpha_i$ (size $a_i$) or $\xi_i$ (size $b_i$) inside that block. At an inactive
seed set $\gamma_i=w_i/a_i$ using the original inactive label and $L_i=s_i$. Use
the phase
\begin{equation}\label{eq:3}
 \frac{z^*z}{D}+\frac{Ux}{D}+\sum_i\left(
 \frac{s_i(v_i-x)}{r_i^2}+\frac{L_i v_i}{r_i}+\gamma_i x+
 \frac{\alpha_i c_i^a}{a_i}+\frac{\xi_i c_i^b}{b_i}
 \right).
\end{equation}
Use standard representatives for $s_i$. The restriction to $H$ is precisely its
full dual, with no repeats. In fact $x=0$ and $v_i=r_i b$ give $s_i b/r_i$ modulo
one from the two terms in $v_i$. The coefficient $\gamma_i$ uses the label
\emph{before} subtraction, including at an inactive seed. We verify the other tiles
by taking a difference of two columns.

\smallskip
\noindent\emph{Dependence.} On a switched dependence slice the sum vanishes unless
all indices except $P_i^*$ agree. In that case the translating shift has low $i$
and useful $i$ zero. The $\gamma$'s are unchanged, and any seed change affecting
$U$ has horizontal shift divisible by $D$. The slice contribution is unchanged.
More explicitly, the only possible $L$ change is on $i$ itself. A change of $U$
requires $i$ to be an inactive seed in the dual region, in which case all
horizontal shifts tested for that channel are divisible by $D$. The unchanged
full-$H$ sum cancels.

\smallskip
\noindent\emph{Cycles.} Summation in $z$ and all high lifts forces
$z^*$ and all the $s_i$ to agree for a nonzero sum. A changed useful frequency off
the cycle cancels. A changed one on it cancels unless the next $L$ difference acts
nontrivially on the specified next digit, by summing over its useful offset. Here a
change in $L$ supported on a different CRT digit pairs trivially
with that low offset. Thus a surviving change would propagate along the entire
cycle, with every specified digit selected. This contradicts the allowed word or
the seed exclusions. An inactive seed has no $L$ change.

\smallskip
\noindent\emph{Activation.} Ordinary activation fixes $z^*$ and all indices off the
tested channel by the free factors. Then $U$ is fixed. Seed activation fixes
$s_j,P_j^*$ off the tested channel, leaving $z^*$ possibly changed. There the other
$L_j$ terms are integral on the high lifts of low zero, and their $\gamma_j f$
terms are integral by construction. In both cases the phase difference that remains
is the difference of
\begin{equation}\label{eq:4}
 L_i l/r_i+\gamma_i f+\langle P_i^*,e_\delta\rangle
 \quad\text{with } U\tau/D\ \text{added in a seed test}.
\end{equation}
Indeed $s_i(v_i-f)/r_i^2$ is integral. Here $\langle P_i^*,e_\delta\rangle$ is the
sum of the two
fractional coordinate pairings. The terms involving $\gamma_i,e_\delta$ do not
depend on $l,\tau$ modulo one. Summation forces equal $L_i$ and, for seeds, equal
$U$.

In the seed case equality of $U$ fixes the region, copy and all the other inactive
labels. At an active seed it fixes $z^*$ as well. For ordinary or active channels,
equal shifted labels mean that the original label difference equals the relevant
useful frequency difference. The remaining sum is thus a character sum over the
corresponding list \eqref{eq:1}. At an inactive seed equal $U$ gives
$w_i-w'_i=\alpha_i-\alpha'_i$ and equal $L_i$ fixes $s_i$, so the first list
applies. In every case a nonzero sum requires equal useful indices, hence equal
original labels and identical columns.

\smallskip
\noindent\emph{The order-two element.} In cyclic notation write \eqref{eq:3} as
$\theta x+\nu v/m$. There is no $y$ coefficient. The unique order-two element
$M=m/2$ in $C_m$ has $C_D$ component $D/2$ and all others zero. Thus $\nu=z^*\bmod
2$. All denominators in $\theta$ other than $D$ divide $M$, and $M/(D/2)$ is odd.
We get
\begin{equation}\label{eq:5}
 M\theta+\nu/2=0\bmod 1.
\end{equation}
This completes the proof of Proposition~\ref{prop:cyclic}.
The congruence \eqref{eq:5} is the compatibility needed in the next step.

\section{Simultaneous equations in the integer lattice}\label{sec:sim}

\begin{proposition}\label{prop:sim}
One can compute a finite family of finite sets in $\Z^3$
of the same size with a supplied common rational spectrum.
The family has a common complement exactly when $W$ tiles.
Every common complement has trivial period group.
\end{proposition}

In this section subscripts $i=1,2$ name entire systems, $j=3-i$, and $F_{i,k}$
ranges over the finite sets of system $i$, starting with $H_i$. In lattice
coordinates $(X,V_1,V_2)$ let $E_i$ be the unit vector in $V_i$. Use the same
letters $H_i$ for the lattice sets $R_i[0,h_i-1]E_i$. Set
$\epsilon_1=0,\epsilon_2=1$, and
\[
 T_0=H_1+H_2.
\]
For each $F_{i,k}$ lift its elements $(x,y,v)$ to
\begin{equation}\label{eq:6}
 (X,V_i,V_j)=(M_j x,\ \widetilde v+M_i x,\ m_j y),
\end{equation}
where $\widetilde v$ is any integer representative. Call the lift $L_{i,k}$.
Include the equations with tiles
\[
 T_{i,k}=L_{i,k}+H_j .
\]
All these sums are direct since the $H_j$ digits are distinct modulo $m_j$ and
\eqref{eq:6} is injective after reduction in $V_i$ with $x$ fixed. In particular
all tiles have size $h_1h_2$. Include $T_0$ itself, and \emph{two} lifts of $H_i$
for each $i$ differing at one point by $m_iE_i$. We may choose all the lifts other
than the base with pairwise $V_i$ spacings greater than $2m_i$ within each list,
including after the single change. This freedom will simplify the geometry.

\subsection{Excluding individual periods}

For a common complement $A$ put $B_i=A\oplus H_j$, so $1_{B_i}=1_A*1_{H_j}$. These
sums are direct by $T_0$. Subtracting the equations for the two lifts of $H_i$
gives
\[
 1_{B_i}(\cdot-m_iE_i)=1_{B_i}.
\]
For each fixed coset of $X\bmod M_j,\ V_j\bmod m_j$, choose an even representative
$r$ of the former and a representative $b$ of the latter. Introduce coordinates
\begin{equation}\label{eq:7}
 X=r+M_j x,\qquad V_j=b+m_j y,\qquad v=V_i-M_i x\bmod m_i.
\end{equation}
Here $[x]_2=[X]_2$ since $M_j$ is odd. Indeed $1_{B_i}$ is well defined as a binary
function of $(x,y,v)$ on this coset by the period just obtained. Subtracting a
lifted element $(M_j x',\widetilde v'+M_i x',m_j y')$ subtracts exactly
$(x',y',v')$ in \eqref{eq:7}. The restricted equations are consequently the
common-complement equations for all $F_{i,k}$, with no change of multiplicity. It
follows by Proposition~\ref{prop:cyclic} that the Wang instance is solvable.

 Any period of $A$ is a period of each $B_i$. Given a period $(\Delta X,\Delta V_1,\Delta V_2)$, take
a positive multiple $c$ preserving the two coset coordinates in \eqref{eq:7}.
Its free projection is
$(c\Delta X/M_j,c\Delta V_j/m_j)$.
This must vanish by Proposition~\ref{prop:cyclic}, confining the
original period to $\Z E_i$. Applying this to both $i$ leaves just zero.

\subsection{Synchronizing the two complements}\label{sec:sync}

Fix a Wang tiling and the two cyclic graphs of Section~\ref{sec:inactive}. In
\eqref{eq:7} use the same even representative $r$ for all choices of $b$ in a given
$X$ class. For each plane $X$ there is one active system $i$ with
$X=\epsilon_i\bmod 2$ and one inactive system $j$. For the inactive system the
desired lattice coordinates $V_j$ are a periodic set independent of $V_i$. More
explicitly, for every low residue $a\bmod R_j$ there is exactly one representative
\[
 d_j(X,a)\in [0,m_j-1],\qquad d_j(X,a)=a\bmod R_j,
\]
obtained from its inactive graph after adding the shear $M_j x_j$, where $X=r_j+M_i
x_j$. In the original cyclic coordinates each graph has one point over each low
residue. Adding the shear is a translation of the low group. The representatives
need to agree across \emph{all} active planes of system $i$ in any fixed $X\bmod
M_j$ class. Periodicity under $X\mapsto X+2M_iM_j$ alone would not suffice.

There is a useful choice of the origins in \eqref{eq:7}. For system $j$, choose the
even representative $r_j$ of each class modulo $M_i$ to be a multiple of $m_j$.
Explicitly take $r_j=m_j[Xm_j^{-1}]_{M_i}$, possible since $\gcd(m_j,M_i)=1$. Thus
on its inactive planes $x_j=M_i^{-1}X\bmod m_j$ regardless of $X\bmod M_i$.
Consequently $d_j(X,a)$ depends only on $X\bmod m_j$ there. The same choice is made
for both systems. This coherence is essential when the active system steps in $X$.

Define $A$ on this plane as follows. For every $a$ and $n\in\mathbb Z$ take
\begin{equation}\label{eq:8}
 \begin{aligned}
 V_j&=d_j(X,a)+m_j n,\qquad X=r_i+M_j x_i,\\
 [V_i-M_i x_i]_{m_i}&\in\text{the active graph fiber at }(x_i,n).
 \end{aligned}
\end{equation}
Take \emph{all} lifts in $V_i$. Do this on every plane, exchanging roles with parity.

Adding $H_i$ fills all $V_i$ exactly once at these selected $V_j$, since the active
graph is a transversal of its finite subgroup. This gives precisely the inactive
$B_j$. Adding $H_j$ instead fills disjoint progressions
\[
 d_j(X,a)+m_j n+R_j[0,h_j-1].
\]
They partition the $V_j$ axis. For fixed $b$ and $V_j=b+m_j y$ in \eqref{eq:7}, the
source index $n$ equals
\[
 y+\left\lfloor (b-d_j(X,[b]_{R_j}))/m_j\right\rfloor .
\]
In fact write $b-d_j=m_j q+R_j k$ with $0\le k<h_j$, using $a=[b]_{R_j}$. Euclidean
division gives $q=\lfloor(b-d_j)/m_j\rfloor$ even if $b-d_j<0$, and the incoming
pair is uniquely $n=y+q$ and digit $R_j k$. The correction is constant on the
active parity in that coset, since two such $X$ differ by a multiple of $2M_j=m_j$
and the inactive origins are coherent. Thus $B_i$ is exactly the prescribed graph
with a fixed shift of the active row origin. Its inactive part is independent of
that shift. This proves that both $B_i$ solve all their equations. The same
transversal check gives $A\oplus T_0=\mathbb Z^3$. Both projections have thus been
realized by one binary indicator.

\subsection{The common spectrum}\label{sec:common}

Take any pair of columns $(\theta_i,\nu_i)$ from \eqref{eq:3} for the two systems.
Choose the frequency $(\omega,\nu_1/m_1,\nu_2/m_2)$, where
\begin{equation}\label{eq:9}
 M_2\omega=\theta_1-\nu_1/2,\qquad
 M_1\omega=\theta_2-\nu_2/2\pmod 1 .
\end{equation}
By \eqref{eq:5} the right sides have orders dividing $M_1,M_2$ respectively.
Writing $\theta_i=p'_i/(2M_i)$, the numerator $p'_i-M_i\nu_i$ is even. Set
$\omega=z/(M_1M_2)$ with $z\equiv(p'_i-M_i\nu_i)/2\bmod M_i$ for both $i$. Only the
two \emph{odd} moduli have been combined. The coprime CRT gives a unique
$\omega\bmod1$ of denominator dividing $M_1M_2$.

On \eqref{eq:6} this frequency has exactly the desired phase of system $i$, since
its value is $(M_j\omega+\nu_i/2)x+\nu_i\widetilde v/m_i+\nu_j y$ and $\nu_j y$ is
integral. On $H_j$ it restricts to the column of system $j$. Thus two different
paired indices cancel on $T_{i,k}$ by the first factor if their $i$ columns differ
and by the second otherwise. On $T_0$ these are the complete product characters.
Call the resulting $h_1h_2$ frequencies $\Lambda$. This proves
Proposition~\ref{prop:sim}.

\section{One finite spectral lattice tile}\label{sec:single}

\begin{lemma}\label{lem:one}
Let $T_0,\ldots,T_l\subset\Z^3$ be finite nonempty sets
of common size $n$ with common spectrum $\Lambda$. One can
compute a single set $F\subset\Z^3$ and a spectrum for it,
rational if $\Lambda$ is rational. The set $F$ tiles if and
only if the family has a common complement. If every common
complement has trivial period group, then so does every complement
of $F$.
\end{lemma}

\begin{proof}

Choose a large odd prime $b$, marking $l$ residues of $C_b^3$, one for each nonbase
equation. Choose one lift $t_r$ of each residue so the set $S$ of unmarked lifts
has
\begin{equation}\label{eq:10}
 [-b,b]^3\cap\mathbb Z^3\ \setminus b\mathbb Z^3\ \subset S-S.
\end{equation}
Indeed take the standard representatives plus independent uniform $b\{0,1\}^3$
offsets. For each required difference $d$, step $d\bmod b$ has cycles of length
$b$, giving $b^2(b-1)/2$ disjoint ordered pairs, at most $l$ lost to marks. Each
pair realizes $d$ with probability at least $1/64$ since each coordinate needs
correction $0,b$ or $-b$. The union bound
\[
 (2b+1)^3(63/64)^{b^2(b-1)/2-l}<1
\]
holds eventually. Exhaustive search is effective. With $T(r)$ the equation of the
mark or $T_0$ off marks put
\[
 F=\bigcup_r(bT(r)+t_r).
\]
This set has spectrum $(\Lambda+\{0,\ldots,b-1\}^3)/b$. Distinct base columns
cancel at each residue, and equal base columns with distinct added frequencies
cancel by the full residue sum. A common complement lifts by multiplication by $b$.

Conversely suppose $C\oplus F=\Z^3$. Split each copy by bijectively associating the
points of each $T(r)$ with those of $T_0$, identically off marks. The split centers
$c+bt$, $t\in T_0$, all carry $S$ and are distinct. By \eqref{eq:10} centers at sup
distance at most $b$ are congruent modulo $b$. Thus their auxiliary boxes of side
$b$, using digits $[0,b-1]^3$, are disjoint. Indeed equality of centers would
duplicate every point of $S$,
while overlapping boxes would have centers at distance strictly
less than $b$ in sup norm.

Each split piece has $b^3$ points at uniformly bounded distance from its center.
With $K$ a uniform bound on these displacements, the count of split centers in
$[-R,R]^3$ lies between $(2(R-K)+1)^3/b^3$ and $(2(R+K)+1)^3/b^3$ for large integer
$R$, enlarging $K$ to an integer. The same comparison with the auxiliary digits
bounds the number of holes by $O(R^2)$, hence their density is zero. For each fixed
radius a translate of the whole window is hole-free, since otherwise disjoint such
windows give positive lower hole density. Take translates of the \emph{original}
center indicators and a subsequential limit as these radii grow. Exact covering and
auxiliary covering persist by finite range. Every period of $C$ persists in this
limit.

Boxes covering adjacent sites have centers at sup distance at most $b$.
Connectivity gives one residue class of split centers and hence of original
centers. After translating the limit write them as $bA$ for the original centers.
Reduction in each residue gives $T(r)\oplus A=\mathbb Z^3$ for every $r$. Any
nonzero original period would be divisible by $b$ in the limit and yield a nonzero
common period. This proves the assertion without requiring alignment of the
original assembly.
\end{proof}

Applying Lemma~\ref{lem:one} to Proposition~\ref{prop:sim} proves
the lattice part of Theorem~\ref{thm:main}.

\section{A marked partition of the three-torus}\label{sec:geometry}

We now construct the ball directly from the simultaneous equations.
For $q\in[0,1)^3$ write $F_q=\{d\in\Z^3:q+d\in\Omega\}$.

\begin{lemma}[Geometric realization]\label{lem:geometry}
For the sets $T_0,T_k$ of Section~\ref{sec:sim} with the specified freedom of
representatives, one can effectively construct a rational PL three-ball
$\Omega$ with the following properties. For almost every $q$, the
fiber $F_q$ is an integer translate of one of the sets. Each equation
occurs on a subset of positive measure. In every translational tiling,
the centers lie in one coset of $\Z^3$.
\end{lemma}

We prove the fiber and topology statements here. We finish the proof
of the last assertion in Section~\ref{sec:register}. The basic difficulty is that the
partition must cover the torus, while in the lift we want only a
specified tree of contacts. First we build a neighborhood of a graph
whose edge displacements impose the desired incidences. We then
attach every remaining chamber separately, using different lifts
to prevent further contacts.

\subsection{Cutting before lifting}\label{sec:cut}

Write $\pi:\mathbb R^3\to\mathbb T^3$ for the quotient. A piece is specified by a
compact cut-open PL ball $P$, with its map $p$ into the torus and a chosen lift
$\widetilde p$. The maps on the interiors are embeddings onto pairwise disjoint
open sets. Remove \emph{all interfaces and marked seams} before taking these open
sets, including a disk with the same label on its two sides. Choose a lift of one
interior point of the open cell. Take
the component of the open cell's inverse image containing that lift,
and then take the closure upstairs. This is precisely $\widetilde p(P)$. In fact
the map extends by lifting the compact contractible ball, its interior is dense,
and the continuous compact image is closed and bounded. For example, the ordinary
interior of a solid tube about a coordinate
circle can lift to an unbounded cylinder. The open cell after a transverse
cut has a bounded lift.

We impose the following condition on every piece. If two distinct points of $P$ map
to the same point downstairs, their lift difference must be a nonzero integer
vector. Hence the lifted closed ball is embedded. For a paired disk the difference
is constant on the \emph{closed} disk by continuity, including its rim. Use the
same test on the boundary of two different pieces, now allowing zero. More
precisely a source occurrence at $t$ meets a destination occurrence at $t'$ along
corresponding points of a marked disk exactly if
\[
               t'-t=\widetilde p_{\rm source}(x)-\widetilde p_{\rm dest}(x').
\]
All incidences outside these disks will also be excluded, including vertex-only
incidences. A piece whose closure embeds downstairs is automatically disjoint from
all its distinct deck copies.

With one equation $T(P)$ for each piece use the closed set
\begin{equation}\label{eq:11}
        \Omega=\bigcup_P\ \bigcup_{t\in T(P)}(\widetilde p(P)+t).
\end{equation}
The projected boundary faces, including all marked cuts, form a finite union of
polyhedra of three-dimensional measure zero. The same statement holds on a
fundamental cube cut at its own boundary. Away from these faces, each torus point
has one base occurrence and exactly $n=h_1h_2$ lifts in \eqref{eq:11}. More
explicitly the integer fiber at $q\in[0,1)^3$ is $u(q)+T(P)$, where $\widetilde
p(x)=q+u(q)$. The offset is common to the entire fiber. All pieces used for
equations have positive volume. This argument survives every subsequent subdivision
and change of cutting disk because the interiors and the exceptional faces are
taken \emph{after} the change.

\subsection{The graph carrying the equations}\label{sec:graph}

Take a root $o$ labelled by $T_0$ and a distinct vertex $v_k$ for every other
equation $T_k=L_{i,k}+H_j$. Fix reference lifts of the vertices. Prescribe oriented
edges as follows. An edge of class $d$ goes from its reference source to its
reference destination plus $d$. Cut its thickening across the interior at one
transverse disk, retaining the two half tubes with their incident vertices.
Consequently the previous contact formula gives exactly the class $d$.

\begin{itemize}
\item Two loops have classes $R_1E_1$ and $R_2E_2-(h_1-1)R_1E_1$. Index root
occurrences by $(a,b)$ in $[0,h_1-1]\times[0,h_2-1]$. The first loop joins adjacent
$a$'s. The second has a permissible destination only from $(h_1-1,b)$ to $(0,b+1)$.
Together they give one simple path.
\item Three further loops have classes the three unit vectors. Their cut disks are
reserved for Section~\ref{sec:register}. None of these differences is in $T_0-T_0$,
since both $R_i>1$. In particular the paired disks are exposed in every selected
occurrence.
\item From $o$ to $v_k$ put one edge of class $\ell$ per $\ell\in L_{i,k}$. A
selected destination $\ell'+h'$ with $h'\in H_j$ has a source $h'$ for the edge
$\ell'$. For a different edge $\ell$ the required source would have $V_i$
coordinate $(\ell'-\ell)_{V_i}$ of magnitude $>2m_i$, outside $[0,m_i-1]$. This
holds separately for both copies of the period test. One can choose the initial
spacings $>4m_i$ by successive addition of multiples of $m_i$, then make the
one-point change.
\end{itemize}

Thus the selected contacts are a path with leaves
(Figure~\ref{fig:path}). Every self-seam of the root has nonzero displacement.
Parallel edges below have separate feet and cuts. This is a calculation of the
entire selected graph on these pieces.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.12cm,y=.78cm,thick,font=\small]
\foreach \y in {0,1,2}{
  \draw[->] (0,\y)--(.94,\y);
  \draw[->] (1,\y)--(1.94,\y);
  \draw[->] (2,\y)--(2.94,\y);
  \foreach \x in {0,1,2,3}{\fill (\x,\y) circle (2pt);}
  \draw (0,\y)--(-.48,\y+.31);
  \draw[fill=white] (-.48,\y+.31) circle (2.1pt);
}
\draw[->,dashed] (3,0)--(.09,.97);
\draw[->,dashed] (3,1)--(.09,1.97);
\node[below] at (0,-.08) {$(0,0)$};
\node[below] at (3,-.08) {$(3,0)$};
\node[right] at (3.09,2) {$(3,2)$};
\begin{scope}[shift={(5.05,1.7)}]
 \draw[->] (0,0)--(.8,0);
 \node[right] at (1,0) {$R_1 E_1$};
 \draw[->,dashed] (0,-.9)--(.8,-.9);
 \node[right] at (1,-.9) {$R_2 E_2-(h_1-1)R_1 E_1$};
 \draw (0,-1.8)--(.8,-1.8);
 \draw[fill=white] (.8,-1.8) circle (2.1pt);
 \node[right] at (1,-1.8) {one family of leaves};
\end{scope}
\end{tikzpicture}
\caption{Schematic root path with four columns and three rows.
A dashed edge can start only at the last position of a row. The
open vertices show the leaves for one value of $\ell$ with $i=1$.
The drawing records only the incidences.}
\label{fig:path}
\end{figure}

Embed the finite graph with these classes by rational polygonal arcs. Start in the
cover with paths to the specified endpoints and subdivide into short segments with
movable interior vertices. Use distinct rays near the fixed vertices, including
both ends of a loop. For points on bounded paths only finitely many integer shifts
can meet. For nonadjacent segments the exceptional incidences are avoided by
general position in dimension three, after adding movable vertices on each path so
that unrelated endpoint constraints cannot force a segment. For neighboring short
segments avoid collinearity and all intersections except their joint. Equivalently
choose disjoint small vertex balls, connect the ports outside them by paths in the
prescribed classes and perturb the finitely many polygonal interiors there. The
complement of each ball permits detours on its sphere without changing the class.
Rational approximations preserve all strict separations. These choices can also be
found by enumerating rational arcs with exact segment tests.

\subsection{Splitting the ambient space}

Complete the embedded polygonal graph to a finite rational triangulation of the
torus. One explicit procedure cuts a fundamental cube by rational planes containing
the graph segments as intersections of pairs of planes, including planes through
their endpoints. Refine opposite faces by their common translated subdivisions,
first synchronizing their lower-dimensional intersections. Triangulate cell
boundaries in increasing dimension and cone into each convex cell. A sufficiently
fine starting grid and subdivision keep closed simplices embedded and give an
ordinary simplicial structure on the quotient.

In the barycentric subdivision assign heights zero to barycenters of vertices and
edges and one to barycenters of faces and tetrahedra, extending affinely on flags.
A full flag tetrahedron is the join of one low and one high segment. At height
$0<\tau<1$ its square section consists of $(1-\tau)a+\tau b$, with $a,b$ on the two
segments. These sections agree on common faces. The low spine is the subdivided
one-skeleton, the high spine the subdivided dual graph. The levels at $1/4$ and
$3/4$ leave a lower handlebody $L$, an upper handlebody $R'$ and a product between
their boundary surfaces. To see that the product is PL, compare face posets.
Between two rational intermediate levels the truncated flags have the same face
posets as the corresponding products of the section cells with an interval. Taking
barycentric subdivisions gives compatible rational PL maps. Use four intervening
layers and denote the product coordinates by $S\times[0,4]$.

For detail on the handlebody assertion, over the interior of a spine edge the
complementary link is a polygonal circle. The normal disks are cones on this circle
with the transverse parameter cut at the prescribed height. Cut each edge at two
interior transverse disks close to its ends. The middle portion is a disk times an
interval. The remaining vertex portion is a ball, seen in the vertex star by taking
a small cone on its link sphere and adjoining the short outgoing disk collars in
the disjoint link directions. Equivalently cut the sectors at a fixed small ratio
of the two low coordinates at each end. In each ray of the vertex star the first
height cut or the edge-end cut gives a positive radial extent, and the resulting
faces have the same radial subdivision as on the link sphere. This also proves the
assertion with high and low exchanged. The disjoint closed feet leave exposed
surface patches on the vertex balls and the lateral sides of every edge tube.
Thickening a spanning tree gives a ball and adjoining the remaining handles keeps
its boundary connected. In particular $S$ is connected and orientable.

In $L$ first separate the tubes on unused edges at both feet. Keep their tubes and
all unused vertex balls as separate fillers. Along the prescribed paths join the
subdivision vertex balls to their two retained tubes, using a single interior cut
for each original graph edge. Before taking a quotient at a loop disk the vertex
piece with its half tubes is a ball, by joining balls along disks. No nonprescribed
core contacts arise. The vertex balls at different vertices are separated by the
intervening tubes, and all closed cutting disks at any piece are disjoint. The only
identifications of distinct points of a single core piece are the stated pairs of
loop disks. Their displacements were checked in Section~\ref{sec:graph}. Split $R'$
into vertex balls and edge tubes in the same way as the unused graph, cutting at
the feet. All these fillers can be taken embedded with their closures. This follows
directly for the vertex stars and short edge portions of the subdivided simplicial
graphs, or by further transverse cuts before assigning filler labels. Every filler
has an open patch on the appropriate copy of $S$. Reserve an interior ball of
rational radius $r>0$ in the root away from all cuts.

\subsection{Prisms and ports}

Partition each $C_l=S\times[l-1,l]$ into prisms over embedded polygonal disks in
$S$. The four partitions can differ. All filler chambers, prisms and attachment
tubes have equation $T_0$. Join each chamber to the root by its own arc,
subsequently thickened. A vertical part is called a post. Each start lies in the
exposed root patch at level zero. The two families use horizontal arcs at levels 1
and 3 respectively. Table~\ref{tab:ports} gives the last post of each route. A stop
is in the relative interior of an exposed face of its designated target.

\begin{table}[htbp]
\centering\small
\caption{Final vertical part of each route in $S\times[0,4]$.
The last column lists all layers crossed, in increasing order.}
\label{tab:ports}
\begin{tabular}{@{}clccc@{}}
\toprule
Family & Target & Horizontal level & Stop level & Layers crossed\\
\midrule

A & $C_3$ & 1 & 2 & 2\\
A & $C_4$ & 1 & 3 & 2, 3\\
A & $R'$  & 1 & 4 & 2, 3, 4\\
\midrule
B & $C_2$ & 3 & 2 & 3\\
B & $C_1$ & 3 & 1 & 2, 3\\
B & unused part of $L$ & 3 & 0 & 1, 2, 3\\
\bottomrule
\end{tabular}
\end{table}

Initial posts cross layer 1 for A, layers 1--3 for B. Every post that crosses a
layer lies on a common side of two prisms there. Horizontal routes lie on
interfaces. These incidences allow the carving proof in Section~\ref{sec:carve}.

Choose distinct targets on the exposed patches of the outer fillers. Reserve a
small segment on the exposed root patch disjoint from them. Put the $R'$ points in
edge interiors in the layer 4 triangulation and the $L$ points analogously in layer
1. Select one new target in each triangle interior in these respective layers. Put
all target points chosen so far into edge interiors of a common coarse
triangulation for layers 2 and 3. At each step require a common portion of the
reserved segment to lie along edges. For finitely many points one can prescribe
disjoint short straight segments in small planar PL charts, then triangulate the
rest, retaining the points in the open segments. Choose all marked data rationally.

For each coarse triangle choose its interior center. Join it to all three corners
in layer 2 and to one interior point of each side in layer 3. The three sectors in
each subdivision are disks. The side points can avoid all previously designated
points. In cyclic order at the center the two triples of rays strictly alternate.
Put a target for each sector in its interior on the opposite subdivision's spoke,
away from the center and the outside edges. Retain the induced edge subdivisions on
neighboring triangles. This gives precisely the through-layer and interior-stop
conditions
in Table~\ref{tab:ports}. Figure~\ref{fig:sectors} shows the local choice. Now
choose all starts on a common remaining open subsegment of the reserved segment,
distinct and avoiding all other designated points. Subsequent triangulations of a
prism \emph{face} do not create new chambers.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.82,font=\small]
\foreach \x in {0,7}{
  \begin{scope}[shift={(\x,0)}]
   \coordinate (u) at (0,0);
   \coordinate (v) at (5,0);
   \coordinate (w) at (2,3.2);
   \coordinate (o) at (2.33,1.07);
   \draw[thick] (u)--(v)--(w)--cycle;
   \ifnum\x=0
     \foreach \p in {u,v,w}{\draw[thick] (o)--(\p);}
     \foreach \p in {(2.5,0),(3.5,1.6),(1,1.6)}{
       \draw[dashed] (o)--\p coordinate[pos=.56] (port);
       \fill (port) circle (2.3pt);
     }
     \node at (2.5,-.48) {Layer 2};
   \else
     \foreach \p in {(2.5,0),(3.5,1.6),(1,1.6)}{\draw[thick] (o)--\p;}
     \foreach \p in {u,v,w}{
        \draw[dashed] (o)--(\p) coordinate[pos=.52] (port);
        \fill (port) circle (2.3pt);
     }
     \node at (2.5,-.48) {Layer 3};
   \fi
  \end{scope}
}
\end{tikzpicture}
\caption{The same coarse triangle in the two middle layers. Solid
lines bound prisms in the receiving layer. Each terminal point lies in
one sector interior and on a dashed side of the approaching layer.}
\label{fig:sectors}
\end{figure}

\subsection{Winding without extra contacts}\label{sec:wind}

Each routing surface has simple two-sided curves representing two independent unit
vectors $a,b$ of the deck group. To make one, follow the side of the corresponding
graph handle and connect its two ends in the sphere of the root with finitely many
disk interiors removed. Along subdivided portions bypass the other feet in their
punctured vertex spheres. This follows the prescribed loop up to homotopy in the
handlebody. We use $a$ at level 1 and $b$ at level 3. The two curves need not be
disjoint on a single surface.

In one family, join the projected pairs by disjoint simple arcs avoiding every
unrelated port. Indeed a finite family of disjoint closed intervals with distinct
endpoints in the interior of a connected surface has connected complement. One can
detour around their small separate disk neighborhoods. This permits inductive
choice and removal of any loops in a new connecting arc. Distinct horizontal levels
and avoidance of unrelated posts give disjoint axes in the torus.

Take disjoint parallel copies of the designated simple curve, one for each terminal
port. Arrange that each contains its assigned terminal projection and misses all
other marked points. To do so, choose one auxiliary point on each parallel copy,
initially away from all marks. Move these auxiliary points to the desired positions
by an ambient isotopy fixing the other required marks, namely the nonterminal ports
for this family and the previously placed points. At each step a path avoiding a
finite set can be covered by finitely many disks, and moving a point a short
distance inside a disk is realized by coning its fixed boundary to the moving
point. Apply the isotopy to the whole collection. Thin to disjoint annuli avoiding
all other ports.

In annulus coordinates $(s,t)\in(\mathbb R/\mathbb Z)\times[-1,1]$ with the port at
$t=0$, apply
\[
               (s,t)\longmapsto(s+N(1-|t|),t).
\]
Here $N$ is a separately chosen integer for that annulus. This is a PL
homeomorphism after subdivision, fixed at the annular boundary and returning the
port to its original position. Apply the maps to the \emph{entire arc system} in
that family. No intersection is created. The isotopy scaling the added function
from zero to its final value fixes starts and moves each terminal lift by $Na$ or
$Nb$. Crossings by an arc of another port's annulus do not change its endpoint
displacement. Lift the whole isotopy from the original lift to see this directly.

Here is a uniform metric check. Work in the sup norm with $a,b$ two distinct
coordinate axes, and include all $T_0$ translates from the start. A single turn of
a lifted annulus is compact and all turns are its translates by the corresponding
unit. Every initial lifted arc is bounded. Any of its points during the isotopy is
fixed or stays in \emph{one} lifted annulus, so its displacement transverse to the
winding axis is bounded by the transverse diameter of a single turn. Thus there is
a computable $K\ge1$, independent of the turn counts, with the following
properties.

\begin{enumerate}
\item The selected core and all initial posts are in $[-K,K]^3$.
\item The horizontal A lifts stay within $K$ of $\mathbb R a$, and the B lifts
within $K$ of $\mathbb R b$.
\item Each target with its final post, using the lift specified by the arriving
port, lies within $K$ of its vector $Na$ or $Nb$.
\end{enumerate}

In the third assertion include the whole closed chamber, its bounded original
reference shift, the vertical post and all digit positions. Existence of the bound
follows by lifting the finitely many fixed compact pieces before the isotopy. One
may compute it from lifted polygonal charts. Take turns positive, $>10K$ and
separated by $>10K$ within each family. The resulting target neighborhoods have
mutual distances $>8K$ for distinct targets and the same clearance from the central
box. Each A target neighborhood is also separated from the B strip by $>8K$, and
conversely. Distinct occurrences of one embedded target are disjoint by the
closed-lift test.

Horizontal A can meet chambers only in layers 1 and 2, both B targets. Horizontal B
can meet only layers 3 and 4, both A targets. A final post approaches its own
target from outside and meets its interior face at a single point. No second
occurrence of that target contains that point. The initial post has exactly its own
root incidence by the choice of exposed patch. Distinct axes are already disjoint
downstairs, and a fixed axis is a compact embedded interval, disjoint upstairs from
each of its nontrivial deck translates. This accounts for closed incidences,
including at corners. All exclusions between disjoint compact sets persist in
sufficiently small neighborhoods now that the turns are fixed. At an intended end
choose a product chart away from all other incidences. The post is transverse to
that face there. The thickness near this chart is controlled by the disk
construction below.

\subsection{Coning and terminal disks}\label{sec:carve}

Subdivide the prism boundaries compatibly at all faces, edges, horizontal arcs,
post segments and endpoints. The axes are subcomplexes on the \emph{boundaries} of
the prisms. Barycentric subdivision makes their union full, meaning that a simplex
all of whose vertices lie on the union is contained in it. Subdivide sufficiently
near every endpoint so on the receiving side its boundary star is isolated from the
other axes and lies strictly inside the chosen face chart. In particular marked
vertices of a single simplex are either absent, one vertex, or the endpoints of a
single marked edge.

Cone each triangulated prism boundary to its own interior vertex in a PL ball
chart. Such a chart can be made explicitly by triangulating the base polygonal
disk, mapping it piecewise linearly to a triangulated disk, and extending in the
product. The coarse sectors above are star polygons, or can be subdivided from a
common interior point. A PL map from the abstract cone to the prism fixing the
boundary is obtained by mapping to a convex model, coning there and pulling back.
Use a common refinement wherever these maps change linear pieces. Give each marked
vertex value 1 and every other vertex, including each cone point, value 0. Extend
linearly in the abstract simplices, giving $f$. The boundary traces agree. Take
rational $0<c<1$ sufficiently close to 1.

On the approaching side the tube consists of $f\ge c$. On the receiving side of an
interior terminal face, assign the entire cap from that isolated endpoint to the
target, with the disk $f\ge c$ in the common face retained as a shared disk.
Equivalently, reset this isolated boundary vertex to zero
\emph{only on the receiving side}. On its incident receiving-side simplices all
other values are zero. Its full cap lies there and the change affects no other face
of the target. The approaching trace on the face is the cone disk cut from the
planar star by the level $c$, with boundary $f=c$. The approach and the target
thereby cover their entire common face and share exactly the end disk of the tube.
At outer ends the tube is built just on the collar side and the neighboring graph
piece remains whole. Subdivide the opposite disk in both cases so the two face
complexes coincide. This rule applies also to a target meeting several axes at
separate disks.

Two local ball checks complete the carving argument.

\smallskip
\noindent\emph{Retained prism.} In a prism let $g$ be the boundary function after
any receiving-side resets. At radius $r$ toward a boundary point $q$ the value is
$r g(q)$. The retained region has extent $1$ for $g(q)\le c$ and $c/g(q)>0$
otherwise. This is continuous. For a PL proof, in each cone tetrahedron the new
outer surface comprises the retained base portion and, where present, the plane
cut. Projection from the apex maps each such polygon to the corresponding part of
the original base subdivided at $g=c$, with matching edges and vertices.
Triangulate the projected polygons and lift the diagonals by central projection.
The matched triangulations are abstractly isomorphic, so extending linearly on
cones yields a PL homeomorphism. This argument even permits cycles in the marked
portion of the \emph{boundary}.

\smallskip
\noindent\emph{Tube.} For one axis, before terminal truncation, each tetrahedron
with marks contributes a neighborhood of one vertex or one edge. To see the local
topology directly, normalize the marked barycentric weights by their sum $f$ on
$f\ge c$. Over the interior of a marked edge the resulting map has normal disk
fibers, cones on the link circle of the edge, with the radial parameter $1-f$. Cut
at the middle of each edge by equality of its two marked weights. The part assigned
to a vertex lies in its closed star. Along a ray of that star from the vertex it
ends at the first of $f=c$ or equality with a neighboring marked weight. At least
one of these cuts occurs at or before the link. The extent is positive and
piecewise projective, giving the same PL cone proof as above. The vertex piece is a
ball on the link sphere, or on the link disk for an outer endpoint. Cuts to the
consecutive edge neighbors are disjoint closed disks, since a simplex cannot
contain three marked vertices. At a terminal face use just the approaching half of
the star, whose link is a disk. This removes exactly the isolated far cap described
above. The vertex balls of the interval therefore form a chain attached across
disks, with two disjoint end disks.

Since $f^{-1}(1)$ is exactly the marked subcomplex, compactness allows the tube
thickness to respect every required neighborhood. In particular the cap rim creates
no second selected contact. The approaching prisms sharing that rim are other
targets, excluded at the selected lifts by Section~\ref{sec:wind}. The same check
at initial ends uses the central box. This separates the mere face identifications
of the torus mesh from the actual attachments of the selected solid.

Lift each tube from its initial disk, attach to the target lift determined by its
final disk, and repeat both at every $t\in T_0$. Each such tube adds two edges and
two vertices to the selected tree, one vertex for itself and one for its new
chamber. All disks on a given ball are disjoint with their boundaries. The union is
a PL ball. Indeed the union of two PL three-balls identified on one boundary disk
is a PL three-ball, as one sees by mapping the two boundary disks to the common
equator disk of two solid half-balls, extending over the complementary boundary
disks and coning the boundary maps. The complementary disks exist by the PL Jordan
theorem on the boundary two-sphere. Remove leaves and argue by induction.
Compactness of the abstract union and the incidence check give a homeomorphism to
its image, PL after the indicated subdivisions.

Everything here is effective over the rationals. Lines in rational charts,
intersections, cuts and barycentric refinements are rational. Polygonal surface
paths and disjoint annuli may be chosen by rational triangulations, with disk
motions performed by coning. Alternatively enumerate rational arc systems on the
two levels, lift along each segment, and test the finite disjointness, endpoint and
deck requirements just proved feasible. The finite search for a level near 1
terminates by compact separation. These are finite construction steps with no Wang
oracle.

\section{Registration and Fourier completeness}\label{sec:register}
\subsection{Three pairs of small facets}

Use the three unit loops in Section~\ref{sec:graph}. In the interior of each pair
of lifted disks choose corresponding small rational triangular patches on a flat
chart. Set $\sigma=2r$ using the reserved interior ball. Require from the outset
that all the new triangular facets have diameter strictly less than $\sigma/2$.
Replace a small flat triangle by the three faces to a nearby rational apex,
simultaneously on the two sides of the marked cut. Work in a smaller product
neighborhood of the disk interior. The modification is a change of the cross
section in this neighborhood. Coning within small prisms on the two sides gives PL
equivalence relative to the outside. The seam moves with the graph. Its two lift
traces still differ by the same unit, and every other displacement and selected
contact is unchanged. In particular neither a new piece nor a new equation is
introduced.

For each unit choose one new triangular facet whose unoriented normal line is
unique among all boundary facets except its opposite mate and their digit repeats.
There are finitely many old planes. After fixing a nondegenerate base triangle, the
planes spanned by an edge and a variable apex can avoid every forbidden normal line
by avoiding finitely many proper planes of apex positions. Two distinct faces of
the one nonflat pyramid cannot be parallel. Choose successively, avoiding earlier
lines and preserving the strict size, exposure and separation conditions. This
works with rational points. We can also require that the chosen normal pair
nontrivially
with the corresponding unit direction. These conditions concern
the planar patches even if we triangulate them further.

\subsection{Registration for arbitrary translations}
Let $C$ give any real translational tiling. The interiors are disjoint because an
open overlap has positive measure. The interior ball gives uniform separation and
hence local finiteness, and the union of these locally finite closed tiles covers
everywhere since any open hole has positive measure. In the splitting of the copies
the root centers $C+T_0$ are all distinct, including multiplicity, and separated by
at least $\sigma$.

Fix a chosen facet $D$ on one root occurrence. At a generic relative interior point
the other side requires a coplanar facet with opposite orientation. Indeed only
finitely many tiles meet a bounded neighborhood. Exclude their edges and
intersections with noncoplanar face planes. Approach the point on its exterior
side, use closedness to find a tile there, and exclude any interior incidence by
disjointness. The only possible type of opposing facet is its designated mate. All
candidate root centers for mates touching $D$ lie in one translate of $D-D$, of
diameter at most $2\operatorname{diam}D<\sigma$. Thus at most one candidate exists.
It covers the dense set of generic points and hence all of $D$. Congruent closed
triangles of equal area with this containment coincide, fixing the displacement
exactly. The reverse argument at the mate enforces the opposite displacement. It
follows that
\[
                         (C+T_0)+\mathbb Z^3=C+T_0.
\]

For any occupied coset $b+\mathbb Z^3$, the set $(C-b)\cap\mathbb Z^3$ therefore
tiles $\mathbb Z^3$ with $T_0$. This part of $C$ alone has cube density $1/n$ by
counting a finite exact cover with a bounded boundary margin. Formula \eqref{eq:11}
gives $|\Omega|=n$. Packing disjoint interiors of the full translates in an
enlarged cube bounds the upper density of all centers by $1/n$. Taking just two
occupied cosets would violate the bound. A common translation now makes $C$
integral. This proves
Lemma~\ref{lem:geometry}.

\subsection{Almost-everywhere fibers}
For an integral center set, discard the null union of the finitely many projected
faces from Section~\ref{sec:cut}. At $q+\mathbb Z^3$ coverage is precisely the
equation $C\oplus(u(q)+T(P))=\mathbb Z^3$. A tiling almost everywhere gives this
for almost every $q$ simultaneously at every integer site by countability.
Translating the whole equation removes $u(q)$. Every equation appears on positive
measure, hence all must hold. The converse follows on the same full-measure set. A
period of a nonempty integral set is integral because it is the difference of two
of its points. Section~\ref{sec:sim} now excludes every nonzero real period.

For spectrality, order the finite fibers $F_q$ lexicographically, a measurable
ordering because the ball is bounded and membership measurable. The associated
direct integral is $L^2([0,1)^3;\mathbb C^n)$. For almost every $q$ the matrix
\[
          n^{-1/2}[e(\lambda\cdot(q+d))]_{d\in F_q,\lambda\in\Lambda}
\]
is unitary by Section~\ref{sec:common}. The common phase from $q+u(q)$ multiplies
each column by a scalar of modulus one. Apply this measurable unitary field to the
ordinary torus Fourier basis in each coordinate. Since $e(k\cdot d)=1$ for integral
$k,d$, the result is exactly the normalized basis of exponentials with frequencies
$\Lambda+\mathbb Z^3$. This proves completeness as well as orthogonality.
Spectrality used only the common characters, independently
of solvability. Since the boundary is a finite union of polyhedral
faces, replacing the solid by its open interior changes neither this
basis nor the almost-everywhere tiling equations. This completes
the proof of Theorem~\ref{thm:main}.

\section{Decision and dimension}\label{sec:decision}

\begin{proof}[Proof of Corollary~\ref{cor:decision}]
We use the classical full-plane domino problem of Berger \cite{Berger}.
The required direction of the reduction follows from Durand, Romashchenko
and Shen \cite[p.~15]{DRS}. Given a machine, their construction
effectively produces a finite set of Wang tiles for the unseeded plane.
At successive levels of the hierarchy the available computation time
increases without bound. Simulate the machine on an empty tape and
reject if it halts within the available time. A halting computation
therefore excludes every tiling at a sufficiently high level. If the
machine runs forever the extra check never rejects, and the hierarchical
construction admits a tiling. Thus nonhalting reduces many-one to
existence. Nonexistence has a finite square obstruction by compactness,
so the existence problem is co-RE-complete.

Ordinary color matching defines the two adjacency relations directly.
Conversely split each symbol into finitely many copies specifying a
permitted ordered pair at each of its four incident edges. The symbol
must occupy the appropriate position in each pair. Using the pairs as
edge colors recovers exactly the prescribed relations. Theorem~\ref{thm:main}
now gives computable many-one maps preserving all promises on either
answer. The supplied spectrum is a finite list modulo the integer
lattice.

On the lattice, failure of exact cover on a finite window with all centers that can
meet it is a certificate of nontiling. If every window passes, compactness of
binary indicators supplies a global solution.

For the real problem find a rational tiny cube inside the solid and a rational
bounding box. For a test cube of radius $j$ every relevant center belongs to its
difference with the bounding box. Disjoint translates of the small cube give a
computable finite bound on their number. For each possible count, existence of
centers with disjoint tile interiors and closed coverage of the test cube is
decidable by real linear arithmetic, using finite rational polyhedral membership
and quantification over the test points. Interior membership itself can be
expressed by containment of a small
open cube. The closed and open representatives agree for the almost-everywhere
problem. Passing all windows gives a global tiling. Indeed choose configurations
for increasing windows and take a local subsequential limit of the separated
centers, for example by Hausdorff compactness after adjoining the point at infinity
in the one-point compactification. Finite separation persists. Centers covering a
fixed point lie in a compact set and pass coverage by closedness. An open overlap
in the limit persists under small perturbations, which is impossible. This proves
the upper bound on the promises without any recognition algorithm for the promises
themselves.

The planar rational polygonal theorem of de Dios Pont, Greb\'ik, Greenfeld and Madrid
\cite[Theorem~1.1 and Corollary~1.1]{Planar}, gives existence of a fully periodic
tiling when tileable and decidability in dimension two. A planar rational PL ball
has exactly the required polygonal interior. In $\mathbb Z^2$ use Bhattacharya's
periodic tiling theorem \cite{B} and enumerate finite periods for the positive
semidecision. A finite-index lattice contains a multiple of the standard lattice.
In dimension one the real balls are intervals, and a finite lattice tile has the
finite-window cycle argument from Section~\ref{sec:sound}. This proves both
dimension assertions.
\end{proof}

\section{An exact triangulation with marked seams}\label{sec:mesh}

This section is independent of the proof of Theorem~\ref{thm:main}.
The data give a finite example in which the selected translates form a
PL ball, and a test of what goes wrong if one marked seam is omitted.

\begin{proposition}\label{prop:mesh}
The selected rational complex specified below has $143\,369$ vertices
and $295\,976$ tetrahedra. It is an embedded PL three-ball admitting
an elementary collapse to one vertex. Its boundary has $277\,488$
triangles. Identifying the second end of the row tube with its own
root instead produces a closed boundary of Euler characteristic zero.
\end{proposition}

The example uses a flat routing torus with a cut core slab in place
of the general splitting. Its three returning tubes are handles before
cutting. The square charts allow extra unselected identifications
along their sides. We check all closed contacts after lifting. The
small example itself has a periodic tiling in $\R^3$.

\subsection{Dimensions, chambers and deck vectors}

Write the physical Cartesian axes as $(V_1,V_2,X)$ in this example. Use chart
coordinates $(x,y,z)$ with physical position $(x/1000,y/1000,z/5)$. The chart
periods are $(1000,1000,5)$. In physical deck units the three selected lists are
\[
\begin{aligned}
 T_0&=\{0,3\}\times\{0,5\}\times\{0\},\\
 T_x&=\{6,21\}\times\{0,5\}\times\{0\},\\
 T_y&=\{0,3\}\times\{20,45\}\times\{0\}.
\end{aligned}
\]
The gaps 15 and 25 exceed twice the respective orders 6 and 10. The four characters
$(a/2,b/2,0)$ for $a,b\in\{0,1\}$ are a common spectrum. Each list runs once
through the four sign pairs.

The core in $[-1,0]$ uses the rectangle $[-100,900]\times[-650,350]$ with the
corner $[700,900]\times[150,350]$ cut out, always taking regular closed pieces. In
that corner the top half is $L$ and the lower half is $R$. The two are separate
targets. Before the $x,y$ cuts the punctured square torus times the core interval
is a genus-two handlebody. Its boundary around the missing corner is the boundary
of an embedded small rectangle on the flat torus. The root chart opens that
handlebody along the coordinate cuts. The return wires supply the additional marked
handles. A marked fundamental cut gives the root opposite $x,y$ faces, with paired
pyramidal patches well away from corner identifications. Levels 0 to 4 are a torus
collar. Layers 1 and 4 use the square with lower corner $(0,250)$ modulo the
periods. Layers 2 and 3 use $(500,250)$. In local coordinates $u=[x-500]_{1000}$
and $v=[y-250]_{1000}$ split layer 2 on $u=v$ and layer 3 on $u+v=1000$. Their test
prisms are respectively $u>v$ and $u+v<1000$. They carry $T_y$ and $T_x$. The four
other prism types, two outside targets, core and all wires carry $T_0$.

Table~\ref{tab:routes} gives the actual lifted segments. A route starts at $(s,0)$,
goes vertically to $(s,h)$, horizontally to $(t,h)$ and vertically to $(t,k)$. The
recipient column gives the terminal displacement in physical deck units relative to
the recipient chart.

\begin{table}[htbp]
\centering\small
\caption{The thirteen lifted routes. The entries $s,t$ are pairs in
chart coordinates. The last column is in physical deck units.}
\label{tab:routes}
\begin{tabular}{@{}lrrcclc@{}}
\toprule
Route & $s$ & $t$ & $h$ & $k$ & Recipient & Displacement\\
\midrule

\texttt{row} & $(0,-200)$ & $(3000,-190)$ & 1 & 0 & \texttt{root} & $(3,0,0)$\\
\texttt{next} & $(300,250)$ & $(-2670,5250)$ & 2 & 0 & \texttt{root} & $(-3,5,0)$\\
\texttt{up} & $(0,249)$ & $(50,250)$ & 1 & 4 & \texttt{root} & $(0,0,1)$\\
\addlinespace
\texttt{A3a} & $(0,-635)$ & $(6620,-630)$ & 1 & 2 & \texttt{testX} & $(6,0,0)$\\
\texttt{A3b} & $(0,-625)$ & $(21630,-620)$ & 1 & 2 & \texttt{testX} & $(21,0,0)$\\
\texttt{A3} & $(0,45)$ & $(-4700,50)$ & 1 & 2 & \texttt{c3} & $0$\\
\texttt{A4} & $(0,-310)$ & $(-10500,-300)$ & 1 & 3 & \texttt{c4} & $0$\\
\texttt{AR} & $(0,265)$ & $(-15170,250)$ & 1 & 4 & \texttt{R} & $0$\\
\addlinespace
\texttt{B2a} & $(195,250)$ & $(200,20550)$ & 3 & 2 & \texttt{testY} & $(0,20,0)$\\
\texttt{B2b} & $(205,250)$ & $(210,45540)$ & 3 & 2 & \texttt{testY} & $(0,45,0)$\\
\texttt{B2} & $(605,250)$ & $(610,-6860)$ & 3 & 2 & \texttt{c2} & $0$\\
\texttt{B1} & $(495,250)$ & $(500,-13930)$ & 3 & 1 & \texttt{c1} & $0$\\
\texttt{BL} & $(690,250)$ & $(710,-20750)$ & 3 & 0 & \texttt{L} & $0$\\
\bottomrule
\end{tabular}
\end{table}

The three return wires split off the loop half tubes as separate balls, a
subdivision of the contact path. Gluing a return to its source first gives a free
end at the marked self-seam of the resulting chart. The additional level-2 arc
realizes the row change. For the long routes the two channels are independent even
in their selected shifts. For instance a \texttt{testX} occurrence at $(21,5,0)$
meets \texttt{A3b} from $(0,5,0)$ and has no \texttt{A3a} contact. The routing
table is small enough to permit a direct metric test in place of the winding
estimates.

To construct the mesh, overlay the periodic grid of chart boundaries and the two
diagonals. Split all horizontal segments into chords of convex cells, include
the through-post points, and fan the remaining polygons from interior
rational points. Vertical sides are split at all passing posts. An edge with marked
endpoints which is not on a wire is subdivided before fanning. Each prism boundary
is coned to an interior point, using a kernel point for the reentrant root polygon.
The clipping value is $c=3/4$. Mixed tetrahedra split into tetrahedra and
triangular prisms. Pulling the least vertex in a fixed order modulo periods
triangulates each resulting prism compatibly. On a target the high cap is returned
to the target at the \emph{terminal point only}. Route \texttt{B1} tests this
distinction because its start also borders
\texttt{c1}. Each key replaces a small central triangle of relative scale $1/2048$
by three faces to a rational apex. The two sides receive the same subdivision.

\pagebreak[3]
\subsection{A periodic test of the two projections}
The following periodic control example tests the two projections on a
finite quotient.

On the torus of periods $(18,30,2)$ take $r_0=3,r_1=5$. At height $i\in\{0,1\}$ put
$j=1-i$ and write $p_0,p_1$ for the horizontal coordinates. Let
\[
 a=[p_j]_{r_j},\quad d=a+r_j[a]_2,\quad b=[p_i]_{r_i},
 \quad l=\left\lfloor\frac{p_j-d}{2r_j}\right\rfloor .
\]
Use a center exactly when
\[
 p_j\equiv d\pmod{2r_j},\qquad
 p_i\equiv b+r_i\,{\bf1}_{[l]_3=1,\ b=0}\pmod{2r_i}.
\]
There are 270 centers. Each of the three direct sums has 1080 sites and the
verifier tests every site. The sum with the other channel's digit has stabilizer
precisely the cyclic group of order three generated by $2r_i$ on axis $i$. The
unprojected set has trivial stabilizer \emph{in this finite quotient}. Lifting this
complement gives an ordinary periodic tiling of space by this particular ball. The
entire period lattice
$18\Z\times30\Z\times2\Z$ survives upstairs. Neither the infinite
period exclusion nor the Wang equivalence follows from this calculation.

\subsection{Certificate format and exact embedding}

\begin{proof}[Proof of Proposition~\ref{prop:mesh}]
The standalone reader \texttt{verify\_certificates.py} reconstructs
the following data with integer arithmetic. All indices start at zero.
Here $D$ denotes a common denominator for coordinates, unrelated
to the modulus in Section~\ref{sec:cyclic}.

\begin{itemize}
\item \texttt{mesh.json.gz} contains an integer scale $D$, a list of triples
representing their coordinates divided by $D$, and blocks $[q,S,\mathcal T]$. For
every $t\in S$ take every tetrahedron in $\mathcal T$ at the indicated four
vertices \emph{plus} $t$. The file also records the keys and path endpoints.
\item \texttt{contacts.json} orders the 88 occurrences $[q,t]$. Each disk
$[i,j,\mathrm{pairs}]$ lists the two local index triples of every mating triangle
at occurrences $i,j$. The file also supplies the finite complement.
\item \texttt{boundary.json.gz} gives every exposed triangle as an occurrence
number and its local index triple. The stored boundary and disks are compared
against reconstructions from the tetrahedra.
\end{itemize}

There are 35,682 distinct stored vertices and 73,994 base tetrahedra. To certify
the periodic embedding, orient every nondegenerate tetrahedron positively by its
exact determinant. For each triangle sort its three points lexicographically.
Record
the first point modulo $D$ and the two full signed edge vectors
based there. This is a key for translation by deck vectors. Each
of the $147\,988$ keys has exactly two incidences with the fourth
vertices on opposite sides, as checked by determinants. The sum of absolute
determinants is $6D^3$.

These two facts prove multiplicity \emph{one} on the base torus almost everywhere.
Indeed the periodic sum of tetrahedral indicators is locally finite and constant
off the faces in each region. Across a generic face crossing its jump is zero by
signed cancellation. Polygonal paths can avoid the codimension-two skeleton and all
exceptional face intersections. Hence the count is constant almost everywhere, and
the integral fixes it. Equivalently its distributional gradient vanishes. This
proves interior disjointness, including against all deck shifts.

For the face-to-face conclusion, at any point of the relative interior of a lifted
simplex take all incident tetrahedra reached by crossing paired faces containing
that simplex. Exact face pairing preserves the simplex in each crossing. The local
fan is finite. In a small ball at the point its multiplicity has no jump because
all faces through the point in this fan are paired, and all other faces of the fan
are away from the point. It fills the ball almost everywhere, since it has positive
multiplicity somewhere and total available multiplicity one. No additional
tetrahedron can even touch the point, as its solid angle would force interior
overlap. Applying this to the minimal face at each point proves conformity,
including edges and vertices. This also explains why a volume sum alone would be
insufficient.

Every base tetrahedron occurs at four different deck shifts,
giving degree four after projection of the selected complex.
The selected complex has $143\,369$ vertices and $295\,976$ tetrahedra. Actual
vertex, edge and face coincidences give exactly 87 disjoint disk attachments
between 88 occurrences, with four triangles per attachment. No three occurrences
share a vertex.

The checker reconstructs each axis as a chain of collinear mesh edges, checks the
through-side and terminal conditions, and matches the two entire end disks of each
wire against their specified deck mates even when unselected. The \texttt{up} disk
has 12 triangles after the key change. Each chosen key line occurs only on the
paired faces and their repeats. The two inward directions are opposite. A ball of
radius $1/100$ about the interior root vertex $(3/10,-11/100,-1/10)$ is protected
by the coordinate tests on every boundary triangle. All three keyed diameters are
strictly below $1/100$. The
\texttt{up} piece carries the same four shifts as the root, so
the same separation argument applies there.

\smallskip
\noindent\emph{Links and collapse.}
The boundary counts are
\[
            (V,E,F)=(138746,416232,277488),\qquad V-E+F=2.
\]
Every boundary edge has two incident triangles. Each boundary vertex
link is connected and 2-regular, and the boundary is connected.
The checker also constructs the link of \emph{every solid vertex}
from the opposite triangles in its incident tetrahedra. In each
such triangular complex it tests connectedness and checks that all
vertex links are cycles or paths with the prescribed boundary
condition. The $138\,746$ boundary vertices have surface links
with nonempty boundary and Euler characteristic one. The $4\,623$
remaining vertices have closed surface links of Euler characteristic
two. By classification of compact surfaces these are disks and
spheres, respectively. Hence the solid is a compact PL manifold
with boundary.

There is also a direct collapse certificate. Root the contact tree, remove a leaf
relative to its entire attaching disk, and continue. Within a block pair a free
triangle with its unique tetrahedron until none remain, then a free edge with its
unique remaining triangle, then a free vertex with its remaining edge. The reader
keeps the actual sets of live cofaces and checks
that the proposed pair is free at the time of deletion.
At the end of each dimension it checks preservation of the lower
skeleton. It tries a first-in, first-out order for the free faces
and, if necessary, retries in reverse queue order. All faces of the protected disk
survive. The last root is treated relative to one vertex. Identical translated
block and disk pairs reuse the same sequence. Since the intersection with the
remaining union is exactly the disk, every such pair is free in the global complex
when used. The counts of elementary pairs in descending top dimension are
\[
                         295976,\quad 434720,\quad 143368.
\]
The endpoint is one vertex. Whitehead's theorem on collapsible
PL manifolds \cite{Whitehead} now gives a PL ball. Equivalently,
the boundary is an embedded PL two-sphere, so PL Schoenflies
identifies its bounded side as a ball.

\smallskip
\noindent\emph{Negative control.} Label the root and \texttt{row}
separately. Join the source end and then identify the terminal
disk by the displacement $(3,0,0)$ back to the same root. The reader
finds both four-triangle disks on the actual meshes, removes their
interiors from both boundary surfaces and identifies the two pairs
of rims. The connected closed surface has cyclic links and
\[
                    (V,E,F)=(490,1470,980),\qquad \chi=0.
\]
This is the handle created by forgetting the cut. In the selected
lift the terminal disk can only join a different root occurrence.
\end{proof}

\section{Star centers and boundary regularity}\label{sec:shape}
The construction leaves two natural geometric questions. Can its long
returns be retained in a star-shaped realization? Can its edges be
removed by smoothing? We give separate obstructions. The directional bound uses a
periodic spectrum.
The smoothness and radius bounds hold for arbitrary spectra.

\subsection{Directional phases}

\begin{theorem}\label{thm:star}
Suppose a bounded measurable set $U\subset\R^d$ with nonempty interior is
star-shaped and spectral with a finite set of distinct offsets $\Lambda$ modulo
$\mathbb Z^d$ and full spectrum $\Lambda+\mathbb Z^d$. For a nonzero $v\in\mathbb
Z^d$ let
\[
 Z_v=\{e(\lambda\cdot v):\lambda\in\Lambda\},\qquad
 p_j=\sum_{\lambda\in\Lambda}e(j\lambda\cdot v).
\]
If two interior points differ by $kv$ for an integer $k>0$, then
\begin{equation}\label{eq:12}
             p_1=\cdots=p_k=0,\qquad k+1\le |Z_v|.
\end{equation}
\end{theorem}
Orthogonality separates the frequencies since the Fourier transform
of the indicator of $U$ is nonzero near zero. Thus any spectrum
invariant under $\Z^d$ has finitely many offsets as above.
\begin{proof}

To prove the fiber identity in this direction, orthogonality for distinct integer
frequencies makes the periodic fiber count constant almost everywhere, by
uniqueness of Fourier coefficients. For each pair of distinct offsets, all Fourier
coefficients of the corresponding modulated inner product of fiber columns vanish
for the same reason. Hence the columns are orthogonal on almost every fiber. They
span there by completeness. Otherwise projection of one of finitely many coordinate
vector fields onto their orthogonal complement gives a nonzero measurable
orthogonal field. The matrix is therefore square with orthogonal rows. For any
integer difference carried by two interior points, the same difference occurs on a
positive measure family of fibers by openness, so the corresponding row sum is
zero.

Scale the two points about the star center by $j/k$. Their images remain interior
for $1\le j\le k$, since the same homothety maps small open neighborhoods into the
set. This gives the first assertion. The $k+1$ vectors $(e(l\lambda\cdot
v))_{\lambda\in\Lambda}$, $0\le l\le k$, are orthogonal, and every one is constant
on each equal-phase class. This proves \eqref{eq:12}. \end{proof}

Equality in the support bound would force all multiplicities equal and the phases
to be a rotated set of $(k+1)$st roots of unity, by the row equations of the square
weighted Vandermonde matrix. The box $[0,k+1]\times[0,1]^{d-1}$ attains the bound
with
its usual product spectrum.

Apply \eqref{eq:12} to either transverse axis of Theorem~\ref{thm:main}. Formula
\eqref{eq:9} gives exactly $h_i$ phases there, since restriction to $H_i$ already
separates the $h_i$ columns and the other index never changes $\nu_i$. One interior
patch of the base equation supplies the difference $(h_i-1)R_iE_i$, with
$(h_i-1)R_i\ge h_i$. This contradicts \eqref{eq:12} for any redesign of the rest of
the solid preserving that pair and the spectrum. In particular the obstruction
applies to negative inputs, where there is no tiling set to test.

There is also a translation-only version. If $U$ is star-shaped with two interior
points differing by $kv$, then $\operatorname{int}U-\operatorname{int}U$ contains
the shortened multiples $jv$, $1\le j\le k$. A packing forbids all those center
differences. For primitive $v$ an integral packing has upper cube density at most
$1/(k+1)$ by summing along lattice lines, with $O(R^{d-1})$ end errors on a cube of
radius $R$. Thus any such integral tiling needs $|U|\ge k+1$. The Fourier bound can
be much stronger because it counts distinct phases in a single direction.

There is also a direct test for exposed planar patches. Let one
patch of outward normal $\nu$ be the translate by $p$ of a patch of
outward normal $-\nu$, and repeat both at all positions in a finite
set $T$. Any star center must lie on the inner side of each face
plane, by joining it to points approaching the relative interior
of the patch. For a point $z$ on the second patch the inequalities
on the center $c$ are
\[
      \max_{t\in T}\nu\cdot(z+t)\le \nu\cdot c
      \le \min_{t\in T}\nu\cdot(z+p+t).
\]
Thus the width of $T$ in this direction is at most $\nu\cdot p$.
In Section~\ref{sec:register}, take $p=E_i$ and $T=T_0$. We have
$R_i E_i\in T_0-T_0$, $R_i>1$ and $\nu\cdot E_i\ne0$. The inequality
fails regardless of the length of the connecting tubes.

\subsection{A smooth boundary obstruction}
We say that $U$ weakly tiles its complement if
\[
                  \ind_U*\mu=\ind_{U^c}\quad\text{almost everywhere}
\]
for a positive locally finite Borel measure $\mu$. Removing one
anchored copy from a translational tiling gives such a measure.
Every bounded spectral set has this property by Lev and Matolcsi
\cite[Theorem~1.5]{LM}. See also \cite{KLM1,KLM2} for geometric
consequences of weak tiling.

\begin{proposition}\label{prop:smooth}
In dimension $d\ge2$, a nonempty bounded connected domain with
$C^1$ boundary cannot weakly tile its complement. In particular it
is neither spectral nor a translational tile.
\end{proposition}

\begin{proof}
Use the open representative $U$, locally on one side of its boundary.
For $v\in\operatorname{supp}\mu$ the open sets $U$ and $U+v$ are
disjoint. An intersection would persist for neighborhoods of both
the point and the translation, contradicting the convolution on $U$.
For $x\in\partial U$ let $n_x$ be the outward unit normal and set
\[
          D_x=\{v\in\operatorname{supp}\mu:x\in\partial(U+v)\}.
\]
This set is compact. At a contact the outward normals of the two
domains are opposite, since otherwise their open tangent half-spaces
would give common interior directions.

Take exterior points converging to $x$ inside a small cone about
$n_x$ where the convolution has value one. For each $v\in D_x$ these
points eventually lie in $U+v$. For any other support vector they
eventually lie outside its closure, since $x$ cannot be interior to
a touching translate. All relevant $v$ lie in a fixed compact set.
Dominated convergence gives $\mu(D_x)=1$.

For sufficiently small fixed $t>0$, the point $x+t n_x$ belongs
to $U+v$ for every $v\in D_y$ whenever $y\in\partial U$ is
sufficiently near $x$. Indeed compactness and the local $C^1$
graphs give a uniform inward truncated cone at each boundary point.
For these translates the inward axis at $y$ is $n_y$, and
$x+t n_x-y$ lies in that cone for $|x-y|$ small compared with $t$.
By lower semicontinuity the convolution of the open-set indicator
is at most one everywhere. Hence $\mu(D_x\cup D_y)\le1$, so the
contact sets agree modulo null sets locally.

Let $S$ be a boundary component containing a point of maximum first
coordinate. By connectedness of $S$ the contact sets agree modulo
null sets throughout $S$. Intersect them on a countable dense
subset and use closedness to obtain a single $v$ with
$S-v\subset\partial U$. Jordan--Brouwer separation puts $U$ in
the bounded component of $\R^d\setminus S$. Indeed the open
half-space beyond the supporting plane lies in the unbounded
component, so locally $U$ is on the bounded side, and $U$ is
connected. Consequently the maximum and minimum of every nonconstant
linear functional on $\overline U$ are attained on $S$.
For $v\ne0$ the minimum of $v\cdot x$ on $S-v$ is strictly smaller
than its minimum on $S$, a contradiction. The vector $v=0$ is
excluded by disjointness.
\end{proof}

\subsection{A radius bound for arbitrary spectra}

\begin{theorem}\label{thm:radii}
In $\mathbb R^3$, suppose $B_r(0)\subset U\subset\overline B_R(0)$ up to null sets, $r>0$. If $U$ weakly tiles its complement, then
\begin{equation}\label{eq:13}
                              R/r>2/\sqrt3 .
\end{equation}
\end{theorem}
This excludes spectrality and translational tiling throughout
the stated range, including its endpoint. For actual translational
tilings we give the stronger elementary bound $R/r\ge\sqrt{3/2}$ below.

\begin{proof}

Normalize $r=1$. Write $\mathbf1_U*\mu=\mathbf1_{U^c}$ almost everywhere with $\mu$
positive and locally finite. Null changes are harmless by Tonelli. Assume $R\le
a=2/\sqrt3$ and take $b=\sqrt3$. The measure is supported on distances $d\ge2$,
since otherwise the inner unit balls would overlap in positive volume. More
precisely on $U$ the convolution is zero, and integrating over $U$ forces zero
overlap for almost every translation under $\mu$. Continuity of overlap extends
this to the support.

For a sphere of radius $s$ about zero the fraction in a ball of radius $l$ centered
at distance $d$ is
\[
             H(s,l;d)=\frac{(l^2-(s-d)^2)_+}{4sd}
\]
in the ranges here, by the spherical cap area formula. At radii decreasing to $a$
from above, the exterior equation and the outer ball give $\int
H(a,a;d)\,d\mu\ge1$. At radii tending to $b$ the inner ball gives $\int
H(b,1;d)\,d\mu\le1$. In both cases choose almost-everywhere good radii and pass by
continuity on a bounded range of $d$. For $2\le d\le2a$, the comparison is
explicit,
\[
     H(b,1;d)-H(a,a;d)=\frac{d^2-4}{8bd}\ge0.
\] Above $2a$ the latter fraction is zero. Both integrals must equal one and only
the sphere of distance 2 can contribute to the outer integral.

For clarity we exclude equality, where total cap area alone would be inconclusive.
Push the restriction at distance 2 to the unit sphere by halving and denote it by
$\nu$. The caps with threshold $c=\sqrt3/2$ satisfy
\[
                  \int {\bf1}_{u\cdot v>c}\,d\nu(v)=1
                   \quad\text{for surface-almost every }u .
\]
Indeed along the exterior radii the outer-ball multiplicity is at least one almost
everywhere. In the limit the cap indicators converge in the product of angular area
and the locally finite measure, by dominated convergence since each cap rim has
area zero. Contributions beyond distance 2 have zero limiting integral. The
remaining function is at least one with mean one.

This identity forces uniformity. For a degree $l\ge1$ spherical harmonic $Y$,
integrating the cap against $Y$ gives a constant times $Y(v)\int_c^1 P_l(t)\,dt$
with $P_l$ the Legendre polynomial. This follows by averaging $Y$ around the axis
$v$, giving the unique zonal harmonic $Y(v)P_l(u\cdot v)$, then integrating in
latitude. The Legendre equation gives $\int_c^1P_l(t)\,dt=(1-c^2)P_l'(c)/(l(l+1))$.
The derivative never vanishes here. In the usual descending expansion, the ratio of
the $j$th derivative term at $c$ to the leading term, $1\le
j\le\lfloor(l-1)/2\rfloor$, is
\[
  (-1)^j\left(\frac23\right)^j
  \frac{(l-1)!}{(l-2j-1)!\,j!\,\prod_{i=0}^{j-1}(2l-2i-1)} .
\]
The factorial quotient before the odd product is integral, so each ratio has even
numerator and odd denominator after reduction. Adding 1 cannot give zero. Every
positive-degree harmonic moment of $\nu$ now vanishes, proving uniformity by
polynomial density. Its mass is positive. The full sphere of radius 2 is therefore
in the support. Any positive volume of $U$ at $1<|x|\le a$ would have positive
overlap with a unit ball centered on that sphere, by taking a density point and its
radial direction. This violates the support property. Thus $U$ is the unit ball up
to null sets. Repeating the outer estimate with radius decreasing to 1 gives
integral zero instead of at least one. This proves \eqref{eq:13}.
\end{proof}

For an actual tiling the centers have mutual distances at least $2r$ and covering
radius at most $R$. A Voronoi cell is a bounded polytope since the centers are
separated and relatively dense. At a vertex there are at least four equidistant
nearest centers. For four vectors $v_i$ from this vertex the sum of the six squared
distances is $4\sum |v_i|^2-|\sum v_i|^2\le16R^2$ and at least $24r^2$. This proves
the additional bound.

These results leave open here the existence of a star-shaped spectral
tile in dimension three with no fully periodic tiling, or with no
single period in any tiling. They give no classification of star-shaped
spectral sets outside the stated hypotheses.

\clearpage
\section{Quantitative Riesz bounds for a separate example}\label{sec:riesz}

On a bounded measurable set $U\subset\R^d$ of measure $m>0$
write $u_\xi(x)=m^{-1/2}e(\xi\cdot x)$. We use squared synthesis
bounds. An exponential Riesz basis indexed by $\Sigma$ is complete
and satisfies
\[
 A\sum_{\xi\in\Sigma}|a_\xi|^2\le
 \left\|\sum_{\xi\in\Sigma}a_\xi u_\xi\right\|_2^2\le
 B\sum_{\xi\in\Sigma}|a_\xi|^2
\]
for all finitely supported coefficients, with $0<A\le B<\infty$.
Thus $A\le1\le B$. Put $\kappa=B/A$.

The compactness step in our finite cube test is closely related to
Kolountzakis \cite[\S2, especially (11) and Lemmas~3--4]{K},
who uses near-critical packings to obtain a tiling. Here the
large local counts come directly from finite cubes. Huang
\cite[Theorem~1.1 and (1.6)--(1.8)]{H1} proves right continuity of
the minimum weighted sampling density and characterizes the
critical-density endpoint. In particular a nonspectral set has
a qualitative ratio gap. Indeed at ratio one its minimum density
is strictly above its measure, so the same holds in some right
neighborhood of one. See also Huang \cite[(1.3) and Theorem~1.1]{H2}
on the density curve and Gram volume. We give an independent proof
of a finite cube criterion, effective lower certificates for rational
polyhedra and an explicit bound for the example below.

\subsection{A finite window criterion}\label{sec:window}

\begin{theorem}\label{thm:window}
For positive integers $L$ set $N_L=\lceil mL^d\rceil$, $f_U(\xi)=|\widehat{\mathbf1_U}(\xi)|/m$, and define
\[
 \delta_L(U)=
 \min_{\xi_1,\ldots,\xi_{N_L}\in[0,L]^d}\
              \max_{i<j} f_U(\xi_i-\xi_j)
\]
with empty maximum zero. Then $U$ is nonspectral if and only if $\delta_L(U)>0$ for
some $L$. Any exponential Riesz basis satisfies
\begin{equation}\label{eq:14}
                 \kappa\ \ge\ \frac{1+\delta_L(U)}{1-\delta_L(U)}
                 \quad\text{for every }L.
\end{equation}
In particular a quantitative gap exists for every bounded nonspectral tiling ball,
and a strict positive lower certificate can be found by a terminating search on
each nonspectral rational polyhedral input. The theorem supplies locally uniform
bounds under symmetric difference.
\end{theorem}

\begin{proof}

A Riesz frequency set $\Sigma$ is separated, since two approaching frequencies give
a two-column Gram eigenvalue tending to zero. Write $Q_T=[-T,T]^d$, and let
$v_\lambda$ be the biorthogonal basis. Then
\[
 1=\sum_{\lambda\in\Sigma}
     \langle u_x,u_\lambda\rangle\langle v_\lambda,u_x\rangle ,
 \qquad
 \int_{\mathbb R^d}\langle u_x,u_\lambda\rangle
          \langle v_\lambda,u_x\rangle\,dx=1/m
\]
by duality and Plancherel, with either consistent inner-product convention.
Cauchy--Schwarz and the two Bessel bounds give absolute summability
of the products, uniformly bounded on the testing cube.
The dual Bessel bound is $1/A$ and $\|v_\lambda\|\le1/\sqrt A$. Integrate the first
identity on $Q_T$ and fix $H>0$. For $\lambda\in Q_{T-H}$ the error on replacing
its integral by $1/m$ is bounded by $(mA)^{-1/2}\|f_U\mathbf1_{Q_H^c}\|_2$ by
Cauchy--Schwarz. The boundary strip $Q_{T+H}\setminus Q_{T-H}$ has $O_H(T^{d-1})$
frequencies, each with bounded integral in absolute value. For the outside terms,
\[
 \int_{Q_T}\sum_{\lambda\notin Q_{T+H}} f_U(x-\lambda)^2\,dx
       \le C |Q_T|\int_{Q_H^c} f_U^2
\]
for $T\ge1$, by changing variables and bounding the number of frequencies in a
translated cube by separation. Cauchy--Schwarz with the dual Bessel bound controls
the corresponding sum of products. Letting first $T$ then $H$ grow gives
$\#(\Sigma\cap Q_T)/|Q_T|\to m$. Averaging a moving cube of side $L$ now gives some
translate containing $N_L$ points. Otherwise its count would always be at most
$N_L-1<mL^d$. The denominator in \eqref{eq:14} is positive because any nonzero
frequency
has normalized Fourier modulus strictly less than one on a set of
positive measure, and the trial points may be chosen distinct.
For $N_L\ge2$, applying the principal two-column eigenvalues $1\pm
f_U(\xi_i-\xi_j)$ gives \eqref{eq:14}. For $N_L=1$ the bound is trivial. This also
proves the zero condition for spectra.

Conversely suppose all the minima vanish. Compactness gives orthogonal clouds $P_L$
of $N_L$ points in $[0,L]^d$, uniformly separated by continuity at zero. Bessel
gives
\[
             0\le D_L(x)=1-\sum_{\lambda\in P_L} f_U(x-\lambda)^2\le1.
\]
Its integral over $[0,L]^d$ is $o(L^d)$. Indeed $\int f_U^2=1/m$, and every point
at sup distance $H$ from the boundary or more contributes at least
$1/m-\int_{Q_H^c} f_U^2$. Only $O_H(L^{d-1})$ points lie closer. The same two
limits prove the estimate.

For a countable dense list $x_j$ choose translations $y_L$ along a subsequence so
that $D_L(x_j+y_L)\to0$ for each $j$. For any finite initial list this follows by
averaging the sum over the inner half cube once $L$ is large. Take a locally
convergent subsequence of the translated clouds $P_L-y_L$, using uniform separation
and the compactification argument of Section~\ref{sec:decision}. The limit is
orthogonal.

No mass in the sums escapes at infinity. To see this, $g=f_U^2$ is integrable with
compact Fourier support contained in the closure of $U-U$. Choose a Schwartz
function $\psi$ whose Fourier transform equals one on that compact set, so
$g=g*\psi$. For any separated cloud with the fixed separation, the sum of $|\psi|$
on every translate is uniformly bounded and its far tails uniformly small by
summing over unit cubes. In the convolution split off the integrable tail of $g$,
then apply this uniform tail bound to the remaining bounded range of its argument.
Thus the limit saturates Bessel at each $x_j$. All $u_{x_j}$ belong to its closed
span, and their span is dense by continuity and uniqueness of Fourier transforms.
This proves spectrality.

If $\delta_L(U)>0$ and $|U\triangle U'|=\tau$, then $\lceil |U'|L^d\rceil\ge N_L$
whenever $(m-\tau)L^d>N_L-1$. A normalized Fourier modulus changes by at most
$2\tau/m$ by adding and subtracting the same unnormalized transform with
denominator $m$. Keeping the first $N_L$ points gives
$\delta_L(U')\ge\delta_L(U)-2\tau/m$ in \eqref{eq:14} for $U'$. A compact family of
nonspectral sets in the indicator $L^1$ metric therefore has a common positive gap
by a finite subcover.

For rational polyhedra the volume is computable exactly, and the Fourier modulus
admits a computable Lipschitz bound from a bounding box. Evaluate on successively
finer finite product nets with rational error bounds, for example by integrating
polynomial Taylor approximations on a rational triangulation and bounding the
remainder. The phase uses the elementary computable constant $\pi$. Subtract the
net and integration errors from the smallest sampled maximum. Dovetail in $L$ and
precision. Positivity will be detected on every nonspectral input. This assertion
provides a semidecision and has no efficiency guarantee. No single numerical
constant independent of the family is asserted.
\end{proof}

\subsection{The crossed-caps ball}\label{sec:caps}

\begin{theorem}\label{thm:gap}
There exists a periodically tiling rational polyhedral PL three-ball
which has an exponential Riesz basis and for which every such basis,
with arbitrary real frequencies, satisfies
\begin{equation}\label{eq:15}
                         \boxed{\kappa>1301/1299}.
\end{equation}
In particular this ball is nonspectral.
\end{theorem}

The proof uses the energy of an entire Gram row to count conflicting
pairs of frequencies. We first give the geometry and then prove
the bound in the next two subsections. The ball here is distinct
from both spectral balls of Corollary~\ref{cor:examples}.

\smallskip
\noindent\emph{Finite input.} Use $H=C_{12}^2$ and
\begin{align*}
 B_0&=\{(j,0):j\in C_{12}\},\qquad B_1=\{(j,-j):j\in C_{12}\},\\
 B_2&=\{(3c+4a,4a+6b):0\le a<3,\ 0\le b,c<2\}.
\end{align*}
Take five layers $(B_0,B_2,B_2,B_1,B_1)$ indexed by $t=0,\ldots,4$ and map by
$\Phi(x,y,t)=(25x+36t,y)\bmod(60,12)$. Call the standard representatives $A_-$. The
set of 60 points is the finite example of Zhang
\cite[\S3, Theorem~3.1 and Proposition~3.4]{Zhang}. We need only
its explicit coordinates and complement. Put
\begin{gather*}
 n_1=60,\quad n_2=12,\quad k_1=20,\quad k_2=100,\quad N=n_i k_i=1200,\\
 F=A_-+\prod_{i=1}^2 n_i[0,k_i-1],\qquad n=|F|=120\,000 .
\end{gather*}
For $f=(0,5,0,7,9,2,10,4,7,8,10,10)$ the 720 sums of $A_-$ with $\Phi(f(y),y,0)$,
$0\le y<12$, are distinct modulo $(60,12)$, checked directly in the verifier.
Consequently these latter 12 representatives plus $N\mathbb Z^2$ tile with $F$.

Take a nonsingular integer horizontal map $L$ separating both coordinates of
distinct points by at least four. For example shear $x$ to $x+2000y$, then $y$ to
$y+2000(x+2000y)$ and scale both by four. Both differences are nonzero before
scaling because the original
coordinate differences are at most $1199$ in modulus and the
shear factor is $2000$. The image still tiles periodically by adjoining coset
representatives for the image lattice to the transformed complement. Use centers
$T$ given by $(LF,0)$ with any one center raised by one. Taking every integer
height in the horizontal complement gives a periodic complement to $T$, since for
each horizontal position the height correction is uniquely determined.

\smallskip
\noindent\emph{The fundamental cell.} Choose one integer $M$ larger
than $|m_i|+2$ for both coordinates of every horizontal vector
$m$ from a low center to the raised one. On $[0,1]$ let $p$ vanish on the middle
third and interpolate linearly to $-M,M$ at the respective ends. On the top of a
unit cube use the chart $(u+p(y),y)$ and on the bottom use $(v,t+p(v))$. Extend
each shear constantly for depth $w/3$, taper to zero at depth $w$ using linear
interpolation on the two triangles of each knot rectangle in controlling coordinate
and depth, and keep the rest unchanged. Use $w=(1/(12n))^3/80$. The result is a PL
ball, invertible by subtracting the known shifts, and a fundamental cell by
reducing the controlling coordinate first at each height. Its indicator differs
from the unit cube in $L^1$ by at most $4w$.

Same-height copies are separated even at corners by their unsheared controlling
coordinate. The low and raised cells meet only in the common end plane. In that
plane their contact conditions are
\[
                 u=m_1+v-p(y),\qquad t=y-m_2-p(v),\quad u,v,y,t\in[0,1].
\]
They force $|p(y)-m_1|\le1$, $|p(v)+m_2|\le1$, on single outer linear branches.
Thus the contact region in $(y,v)$ is convex with an interior point where
$p(y)=m_1,p(v)=-m_2$, and maps affinely and injectively into the plane. Each
contact is a disk. Distinct contacts are disjoint because the low cells are
disjoint. The contact tree is a star, giving a PL ball as before.

The unmodified cell already suffices. One may also make matched
pyramidal changes to it. On small exposed flat opposite mid-face patches away from
all contacts, shift each paired face by the same graph $\alpha(\rho-\|s\|_1)_+$ in
physical tangential coordinates $s$, with rational $0<\alpha<1/3$ and sufficiently
small $\rho<w/100$. The paired translations preserve the fundamental cell property
and the disks. Thus for the resulting common cell $C_*$, with $\rho=0$ for the
unmodified version,
\[
              \|\mathbf1_{C_*}-\mathbf1_{[0,1]^3}\|_1
                  \le 4w+6\rho<\eta=10^{-8}.
\]
The solid $U=T+C_*$ has volume $n$ and tiles periodically.

An exponential Riesz basis exists. Choose a rational $v$ with all $e(v\cdot t)$
distinct on $T$, by avoiding finitely many congruences. The offsets $jv$, $0\le
j<n$, with all integer translates give the fixed invertible Vandermonde matrix on
the copies over $C_*$, up to unitary column modulations. The integer Fourier basis
on the fundamental cell and this finite matrix give the Riesz property. Inequality
\eqref{eq:15} will in particular prove nonspectrality.

\subsection{The conflict graph and the mask estimates}

Fix an exponential Riesz basis with frequency set $\Sigma$.
Choose one shift $z$ uniformly on the two-torus. For each
$\lambda\in\Sigma$, write the coordinates of
$L^{\mathsf T}\lambda_{\rm hor}+z$ modulo one as
\[
 \rho_i=a_i/n_i+b_i/N+w_i/N,\qquad
 0\le a_i<n_i,\quad 0\le b_i<k_i,\quad 0\le w_i<1,
\]
where $a_i,b_i$ are integers. Group the frequencies by $(b_1,b_2,a_1\bmod5)$. There
are $5k_1k_2=n/12$ groups. In a group use labels $(5a_1,a_2)\bmod12$. At rational
differences $d_i/n_i$ where $d_i=a_i-a'_i$ and $5\mid d_1$, set
$(u,v)=(5d_1,d_2)\bmod12$. These labels determine the rational difference uniquely
modulo one. By the five layers its unnormalized exponential sum (mask) on $A_-$ is
\begin{equation}\label{eq:16}
 \begin{aligned}
 C(u,v)&=12[u=0]+24[u=v]\\
 &\quad+2(1+\mathrm i^u)(1+(-1)^v)\sum_{j=0}^2e(j(u+v)/3).
 \end{aligned}
\end{equation}
The brackets denote indicators. To see the identity, use
$d_1=5u$ modulo $60$. The term $36t$ in $\Phi$ gives an integral
phase, while the two linear layers contribute the first two
summands and the two $B_2$ layers give the last.
Join a pair by a conflict edge when they are in the same group and this mask is
nonzero, including coincident labels.

A group has independence number at most ten. Indeed \eqref{eq:16} has nonnegative
real summands after combining the last term, and a zero requires distinct first
labels and distinct first-minus-second labels. Within each of six classes
$(u+v\bmod3,v\bmod2)$ of individual labels, first labels of an independent family
must differ pairwise by two modulo four. Each class has capacity two and a
doubleton has common first-label parity. If there were at least eleven independent
labels, take exactly eleven.
These would use five doubletons and one singleton. Let $r,s$ count odd first labels
and odd first-minus-second labels. Each is 5 or 6 because the eleven first labels
are distinct
modulo $12$, as are the eleven differences. If the singleton has even second label,
the six points on the odd side have an even count $j$ of odd first labels, so
$r-s=2j-6$, impossible. If the singleton has odd second label, the even side
similarly gives $r+s=5+2j$, impossible. A ten-point witness is
\[
             (0,0),(1,0),(2,0),(3,4),(4,1),(5,1),(6,0),(7,9),(8,0),(10,1).
\]
Deleting one endpoint per conflict edge therefore leaves at most $5n/6$ points
across the groups.

Let $\sigma(x)=|\sin(\pi x)/(\pi x)|$ with $\sigma(0)=1$. For the 39 nonzero masks
the following bounds hold uniformly at offsets $(s_1,s_2)/N$, $|s_i|\le1$. The last
column of Table~\ref{tab:mask} bounds the modulus of
the perturbed mask divided by $60$ from below.

\begin{table}[htbp]
\centering\small
\caption{Nonzero masks and lower bounds after perturbation.}
\label{tab:mask}
\begin{tabular}{@{}ccc@{}}
\toprule
$(\operatorname{Re}C,|\operatorname{Im} C|)$ & Count & $c_{uv}$\\
\midrule

$(60,0)$ & 1 & $99/100$\\
$(36,0)$ & 1 & $59/100$\\
$(24,0)$ & 15 & $38/100$\\
$(12,0)$ & 10 & $18/100$\\
$(12,12)$ & 12 & $25/100$\\
\bottomrule
\end{tabular}
\end{table}

We give the exact arithmetic for Table~\ref{tab:mask}. For each $u$ take the unique
$d_1\in\{0,5,\ldots,55\}$ with $5d_1\equiv u\bmod12$. For $(x,y)\in A_-$ set
$k=d_1x/5+vy\bmod12$, $X=2x-59$, $Y=2y-11$. Centering the perturbation only
multiplies the sum by a phase. The new angle at this site differs by
$\pi(s_1X+s_2Y)/N$. The maximum of $\sum (s_1X+s_2Y)^2$ is attained at a corner of
the square and equals 76536. Thus the total quadratic remainder of the vector
Taylor expansion is below $27/100$, by $\pi<22/7$.

Write $C=a+\mathrm i b$, $\epsilon=\operatorname{sgn} b$. Project onto its unit
direction. For cosine use the integer table
\[
 P=(2000,1732,1000,0,-1000,-1732,-2000,-1732,-1000,0,1000,1732)
\]
divided by 2000, and for sine use $Q_k=P_{k-3}$. The approximation error is less
than $1/2000$ by squaring 1732 and 1733. Set
\[
 D_{uv}=\max_{\pm}\left|\sum(Q_k-\epsilon P_k)(X\pm Y)\right|.
\]
Since $(1+|\epsilon|)\sum(|X|+|Y|)\le4500$, an unnormalized lower bound is
\[
 \left(a+|b|-\frac{22(D_{uv}+4500)}{7\cdot1200\cdot2000}\right)
 \begin{cases}1 & b=0,\\7071/10000 & b\ne0\end{cases}
 -27/100 .
\]
The 144 evaluations, including the vanishing radical coefficients in the rational
masks, are exhaustively checked by the integer and rational loop in
\texttt{verify\_certificates.py}.
The loop works with coefficients of $1,\sqrt3$ in twice each
trigonometric value. In this projection the linear term is bounded by maximizing a
linear functional over the four sign choices for the residuals. The factor
$7071/10000<1/\sqrt2$ is used only for the masks with $a=|b|>0$, after checking
positivity of the preceding parenthesis. The displayed bound is at least $60c_{uv}$
in all 39 cases. In particular
\begin{equation}\label{eq:17}
       \sum c_{uv}^{-1}<146,\qquad 243\sum c_{uv}^{-2}<385^2 .
\end{equation}

\subsection{Counting conflicts by row energy}
\begin{proof}[Proof of the strict bound in Theorem~\ref{thm:gap}]

Suppose $\kappa\le1301/1299$, and put $r=1/1299$, $\varepsilon=2/n$,
$\eta=10^{-8}$. For the synthesis Gram operator $G$ we have
\begin{equation}\label{eq:18}
     \sum_{\mu\ne\lambda}|G_{\lambda\mu}|^2
           \le (B-1)(1-A)\le ((B-A)/2)^2\le r^2.
\end{equation}
The first inequality is the diagonal of $(G-AI)(BI-G)\ge0$ using unit diagonal of
$G$. The last uses $A\le1$.

Consider pairs in a common moving half-open physical unit cube. For a fixed
$\lambda$ call $\mu\ne\lambda$ a candidate if $\Delta=\lambda-\mu\in(-1,1)^3$ and
\[
 L^{\mathsf T}\Delta_{\rm hor}\equiv
             (d_1/n_1,d_2/n_2)+(s_1,s_2)/N\bmod1
\]
for a conflicting rational difference and $|s_i|<1$. The rational label and
residual are unique since the grid spacings exceed $2/N$. A candidate becomes a
conflict under the common shift $z$ with probability $\prod_{i=1}^2(1-|s_i|)$.
Indeed subtracting the rational part removes multiples of $k_i$ small bins and the
remainder shifts a uniform fractional bin coordinate by $s_i$. A carry changes
$b_i$ by one, and no carry gives the prescribed difference. Conversely these are
all conflicts except null boundary cases. The measure of physical cube origins
containing both points is
\[
                   P_3(\Delta)=\prod_{l=1}^3(1-|\Delta_l|).
\]
Thus the integrated weight of a directed pair is $P=P_3(\Delta)\prod_i(1-|s_i|)$.

Set $S_3=\prod_l\sigma(\Delta_l)$. The progression factors of the unraised center
mask are at least $\sigma(s_i)$ since $|\sin(\pi s_i/k_i)|\le\pi |s_i|/k_i$.
Raising one point changes the normalized center mask by at most $\varepsilon$. The
common-cell modulus differs from the cube modulus $S_3$ by at most $\eta$. For a
candidate of rational label $(u,v)$ this proves
\[
 |G_{\lambda\mu}|\ge
       c_{uv} S_3 \sigma(s_1)\sigma(s_2)-\varepsilon S_3-\eta.
\]
On $[-1,1]$ we have $\sigma(x)\ge1-|x|$, by $\sin(\pi t)\ge\pi t(1-t)$ for $0\le
t\le1$ using symmetry and the cubic Taylor lower bound on the first
half, where $\pi^2 t\le6$. Multiply the preceding upper bound on $c_{uv} S_3\prod
\sigma(s_i)$ by $P/(S_3\prod\sigma(s_i))\le1$. In the error term containing $S_3$
keep the better factor $P_3$. We obtain
\begin{equation}\label{eq:19}
                c_{uv}P\le |G_{\lambda\mu}|+\varepsilon P_3+\eta .
\end{equation}

For a fixed $\lambda$ and fixed rational label, the five coordinates $(\Delta,s)$
range in $(-1,1)^5$. Partition each interval in thirds, assigning cut points
consistently. At most one candidate lies in a product bin. Two in the same bin
would have rational difference zero, residual and physical differences bounded by
$2/3$, and hence mutual Gram modulus at least
\[
               (99/100)(2/5)^5-\varepsilon-\eta>r .
\]
Here $\sigma$ decreases on $[0,1]$ and $\sigma(2/3)=3\sqrt3/(4\pi)>2/5$. This
contradicts \eqref{eq:18}. There are at most $3^5=243$ candidates per label.

For the $\varepsilon$ term the following improvement is important. Fix one label
and one of the nine bins of the two residual coordinates, with $p\le27$ candidates.
In the probability space of unit cube origins containing $\lambda$, let $E_\mu$
mean that the cube also contains $\mu$. Its probability is $P_3(\lambda-\mu)$. For
two candidates of that bin, either the event intersection has zero measure or the
physical differences are less than one and the mutual rational part is zero. The
same mask estimate then gives
\[
        \Pr(E_\mu\cap E_{\mu'})\le
        \frac{|G_{\mu\mu'}|+\varepsilon+\eta}{(99/100)(2/5)^2}.
\]
Indeed the intersection is bounded by the measure of cube
origins containing the two candidates. This is their physical
overlap weight, controlled by the preceding Gram estimate since
both residual differences are at most $2/3$. For a count $k$ one has
$k\le1+k(k-1)/2$. Sum pair probabilities, using \eqref{eq:18} and Cauchy--Schwarz
on each of the $p$ rows, so the sum of off-diagonal
moduli over unordered pairs is at most $p\sqrt{p-1}\,r/2$. Summing the resulting
estimate over nine bins gives, per label,
\begin{equation}\label{eq:20}
 \sum_\mu P_3(\lambda-\mu)
 \le 9\left(1+\frac{27}{2}
       \frac{(51/10)r+26(\varepsilon+\eta)}{(99/100)(2/5)^2}\right)<25/2,
\end{equation}
where $\sqrt{26}<51/10$. This controls the error of raising one point even on
near-zero progression factors.

Sum \eqref{eq:19} over every candidate in a row. Equations \eqref{eq:17},
\eqref{eq:18}, \eqref{eq:20} and the bin capacity give, by Cauchy--Schwarz on the
entries weighted by $c_{uv}^{-1}$,
\begin{equation}\label{eq:21}
            \sum_{\mu} P
            \le385r+146[(25/2)\varepsilon+243\eta]
            <33/100 .
\end{equation}
On the other hand integrate directed conflicts over physical cube origins in $Q_T$
and the uniform independent $z$. At each such choice their count is at least twice
the number of selected frequencies minus $2(5n/6)$, by deleting one endpoint per
undirected conflict. Divide by $|Q_T|$. The density calculation in
Section~\ref{sec:window} makes the lower limit at least $2(n-5n/6)=n/3$. Each
directed pair contributes at most its full weight $P$. Its first point is in
$Q_{T+1}$, so \eqref{eq:21} and the same density calculation bound the upper limit
by $33n/100<n/3$. This contradiction proves \eqref{eq:15}.
\end{proof}

No independence between distinct pairs under the common shift was
used. The optimal Riesz ratio for this example remains open here.
The mask argument also works for disjoint interiors of the same
center translates of a unit-volume cell satisfying the indicated
$L^1$ tolerance, whenever boundary overlaps are null.

\section*{Reproducibility}
The companion \texttt{verify\_certificates.py} reads
\texttt{mesh.json.gz}, \texttt{boundary.json.gz} and
\texttt{contacts.json} from its own directory. It reconstructs
the relative collapses, checks both selected and unselected seam
pairs, and computes the finite mask inequalities using exact
arithmetic. Running with \texttt{--mutate} deletes a row tetrahedron
in memory and fails the determinant-sum check. The finite-quotient
calculation serves as a periodic control example. No full-size Wang
output was generated. The proof for arbitrary inputs, the analytic conclusions
and the passage from finite checks to PL topology are in the text.

\section*{AI declaration}
Generative language models assisted with the mathematical arguments,
manuscript preparation and verification code.

\end{document}